\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sextic representations in three variables over localisations of number rings},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Sextic representations in three variables\\over localisations of number rings}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct infinitely many recursive, pairwise disjoint
sets of primes over whose localisations one integer sextic
in three witnesses represents every computably enumerable
set of integers after a computable affine change of input.
The same rings admit a polynomial time reduction from
integer circuits to smooth plane cubics in two variables.
An elliptic multiple encodes a matrix completion and a
short real arc selects the input.
A sieve and a second moment over Pell orbits give dense
sets of witnesses using at most three primes beyond the
elliptic denominators.
Complex multiplication bounds the cost of the latter,
so the sum of \(1/\sqrt q\) over the union of the sets of
inverted primes can be made arbitrarily small.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\clearpage
\tableofcontents
\clearpage
\section{Introduction}
The Davis--Putnam--Robinson--Matiyasevich theorem
\cite{DPR,Mat} gives polynomial representations over the
integers for all computably enumerable sets. The number of
witnesses and the choice of ring impose different constraints.
Sun and Xie~\cite[Theorem~1.1]{SX} give four nonnegative or
five unrestricted integer witnesses in their preprint.
Here we allow specified sets of primes in the denominators.
Our conclusions concern these rings. The cases of three
and four unrestricted ordinary integer witnesses remain open
in this work.

Poonen~\cite{Poonen03} used elliptic denominators to obtain
undecidability over large subrings of the rationals.
In the present construction the set
of inverted primes must do two jobs. It selects the multiples
of one rational point that survive the denominator test.
It must also supply many elements of a prescribed sign.
The second requirement is the obstacle to replacing an input
written into many congruences by one variable in a fixed
polynomial.

Eisentr\"ager, Everest and Shlapentokh~\cite{EES} obtained
finite partitions under a rank one elliptic curve hypothesis,
with prescribed densities and undecidability
on each part. Here we seek one fixed sextic for a countable
family of disjoint supports. We also ask how small their
union can be. For the chosen supports the corresponding
subrings of \(\Q\) intersect pairwise in \(\Z\), and the
sextic has no integral witnesses at the designated inputs.
This distinction persists even after finite deletion of primes.

Theorem~\ref{th:six128} gives the three-witness polynomial.
The supports can have any prescribed computable relative
density from zero to one half. They are independent of the
set being represented. To read an input, we replace the
last entry of a partial matrix by a rounded real coordinate.
On a suitable arc positivity forces the required rounding.
We first give a two-unit construction using linear equations
in primes~\cite{TT36}, then replace one unit by a square.
This uses Irving's lattice estimate~\cite{Irving128} and
Iwaniec's half-dimensional sieve~\cite{Iwaniec128}.
Theorem~\ref{th:one128} shows that the separate sign test
on a whole progression requires at least two auxiliary
variables. It does not constrain encodings on thinner sets.

The binary reduction in Theorem~\ref{th:bin128} uses only
the denominator test. It produces a different plane cubic
for each input circuit. The cubic and quintic extensions in
Lemma~\ref{lem:descent128} and Theorem~\ref{th:quintic128f}
have one real place each. This lets us transfer a sign
through the norm without requiring a unit to be a square.
All the positive witnesses can already be taken rational.
We make no assertion about solubility over an entire number
field or its unlocalised ring of integers.

\subsection{The denominator of a witness}
Write \(S_-\) for the primes admitted by the elliptic order
and matrix test, and \(S_+\) for the upper set in
Section~\ref{sec:lit128}. The former has relative density zero,
the latter one half. Theorem~\ref{th:six128} specifies an
auxiliary recursive list \(T'\subseteq S_+\setminus S_-\)
and allows \(S_-\subseteq S\subseteq S_+\) when
\(T'\subseteq S\) or \(S\) has relative density one half.
A common denominator is the least positive integer clearing all
three entries. The following intermediate bound also allows
two prescribed positions in the factorisation to be shared
by several witnesses.

\begin{restated}{th:fast129}
One can make the choices in Theorem~\ref{th:six128}, enlarging
\(T'\) within \(S_+\setminus S_-\) while preserving all its
stated properties, so that the following holds.
For every affirmative input and each allowed \(S\), there is
a Zariski dense set of solutions in \(\Z[S^{-1}]^3\) such
that the part of the common denominator outside \(S_-\)
is squarefree with at most four prime factors. All these
additional primes may be required to exceed any prescribed
bound.
\end{restated}
Theorem~\ref{th:threeprime129} reduces four to three, with
one shared prime in Corollary~\ref{cor:threesync129}.
To see where the primes enter, write the selected difference
as \(d=A/c\), and use \(a=rb+Ln\) for the prescribed residue
\(r\bmod L\). The two denominator contributions on the right
come from \(b\) and \(Q=Acb^2-a^2\).
\[
\begin{tikzcd}[column sep=2em,row sep=1.5em]
 (j_p,Z_p)\arrow[r] & d=Z_p-C_m\arrow[r] & d=w^2+1/V\\
 & (b,n)\arrow[r] & \left(\frac{a}{cb},\frac{(cb)^2}{Q}\right)
 \arrow[u,"{(w,V)}"']
\end{tikzcd}
\]
We use the spacing of quadratic roots as in
Balog, Blomer, Dartyge and Tenenbaum~\cite{BBDT129}.
Counting prime values in several regions together controls
the primes missing from a support of relative density one half.
There is no bound here for the part of the denominator
supported on \(S_-\).

\subsection{Removing the common lower set}
Let \(M_0\) be a number field of odd degree with
\(E_5(M_0)=E_5(\Q)\), or a union of a nested sequence of
such fields, where \(E_5:y^2=x^3-25x\).
A separated sequence consists of nonempty finite sets
\(B_s\) of primes with \(\max B_s<\min B_{s+1}\).
Write
\(\mathfrak w(U)=\sum_{q\in U}(\log q)^{1/3}/q^{2/3}\).

\begin{restated}{th:block129}
For any positive rational \(\epsilon\) and total computable
function \(f_0:\mathbb N\to\mathbb N\), there is a computable
separated sequence \(B_s\subseteq S_+\) with
\[
     \min B_s>f_0(s),\qquad
     \mathfrak w(B_s)<\epsilon\,2^{-s}.
\]
Suppose \(S\subseteq S_+\) contains \(B_s\) for infinitely
many \(s\). Over every ring
\[
       \Z[S^{-1}]\subseteq R\subseteq\mathcal O_{M_0}[S_+^{-1}]
\]
the sextic \(A_6\) with both input maps of
Theorem~\ref{th:six128} gives the same representations, and
the polynomial time reduction to two variables of
Theorem~\ref{th:bin128} still holds.
For every affirmative input, every sufficiently late block
by itself supplies a rational solution of the corresponding
equation. For the sextic it supplies points with squarefree
denominator outside \(S_-\) supported on two or three primes.
The points from the available blocks form a Zariski dense
set. For a finite list of affirmative sextic inputs the
density holds in the product. For lists of length at least two
the only shared prime
outside \(S_-\) is the common prime of Corollary~\ref{cor:threesync129}.
\end{restated}
The key point is that the required elliptic denominators
can also move. A prime in the denominator of a multiple
with prime index determines that index. We quantify this
observation in Lemmas~\ref{lem:cheap129} and~\ref{lem:cmcost129}.
Corollary~\ref{cor:cost129} strengthens the weight to
\((\log q)/(\sqrt q\log(2+\log q))\).
The proof chooses new witnesses for the first finitely
many known affirmative instances at each stage. It uses no
bound on when a given instance will be recognised.

\section{The elliptic point and its local coordinates}
\subsection[Odd orders on the curve with roots 0, 5, -5]{Odd orders on the curve with roots \(0,5,-5\)}
\label{sec:orders70}

\begin{lemma}\label{lem:orders70}
On \(E_5:y^2=x^3-25x\) put \(P=(-4,6)\). Then
\[
     E_5(\Q)=\Z P\oplus E_5[2].
\]
For each odd \(n\ge3\) a good prime \(p\) exists at which
the reduction of \(P\) has order exactly \(n\). Such a prime
can be found effectively. The orders at \(3,7,13,37\) are
\(2,4,5,3\), respectively. In particular if \(Q=[n]P+T\)
with \(T\in E_5[2]\) reduces to \(P\) at both \(13\) and
\(3\), then \(T=O\) and \(n\) is odd.
\end{lemma}
\begin{proof}
The group sizes at three and seven are four
and eight. This follows at three by evaluating the cubic,
and at seven by pairing \(x\) with \(-x\), since \(-1\)
is nonsquare. Reduction injects torsion of order prime
to the residue characteristic~\cite[Chapter~VII]{AEC}.
The two sizes therefore leave exactly the four visible
points of order dividing two.

For the rank use the usual full two-descent with
roots \(0,5,-5\). It maps a point to the square classes
of \(x,x-5\), with the factor vanishing at a root replaced
by the product of its two differences. These classes
multiply under addition, by evaluating the equation of
the intersection with a line at each root. For a line
through a root use the derivative there after removing
the corresponding linear factor. Vertical lines give the
same identity directly. The kernel is twice the group,
by the halving formula in Lemma~\ref{lem:descent128}
(which works over any field of characteristic zero).
Translation by \((0,0),(5,0)\) adds the respective parity
vectors \((0,1),(1,0)\) at five. We can therefore assume
both valuations at five even. Among torsion points this
leaves only the identity. For every remaining point the
valuations elsewhere are even except possibly that of
\(x-5\) at two, by the differences and the curve equation.
The ratio \((x-5)/x\) is positive, so its class is one or
two. It reduces to one at five since \(v_5(x)>0\) would
give \(v_5(x-5)=1\). Two is nonsquare there. The pair
thus consists of two equal signs, giving at most eight
classes before translation. The rank is at most one,
and \(P\) is nontorsion, giving equality.

For a nontorsion rational point \(R\) write
\(x(R)=u/v\) in lowest terms with \(v>0\), and put
\(h(R)=\log\max(|u|,v)\). Duplication gives the pair
\[
                (u^2+25v^2)^2,\qquad 4uv(u^2-25v^2).
\]
Before cancellation its maximum absolute entry lies between
\(\exp(4h(R))\) and \(676\exp(4h(R))\). The common divisor
divides \(2500=4\cdot5^4\). Indeed no other prime than
two and five can divide both entries. At two the numerator
is odd or has order two. At five only \(5\mid u\) needs
attention. The numerator has order at most four unless
\(v_5(u)=1\) and \(25^{-1}u^2+v^2\equiv0\bmod5\).
In that case the denominator has order three.

Put
\(\mathcal H(R)=\lim_{a\to\infty}4^{-a}h([2^a]R)\).
This is the quadratic canonical height with full \(x\)-height
normalisation~\cite[Chapter~VIII]{AEC}. Telescoping gives
\[
 |\mathcal H(R)-h(R)|\le c:=\tfrac13\log2500<3.
\]
The point \(P\) is nontorsion by the torsion calculation.
Since \(x([2]P)=1681/144\), we obtain
\[
       1<\frac{\log1681-c}{4}\le\eta:=\mathcal H(P)
                        \le\frac{\log1681+c}{4}.
\]
If the image of \(P\) in the free quotient had index at
least two, a lift \(R\) of a generator would satisfy
\[
  h(R)\le\eta/4+c\le(\log1681+17c)/16<\log26,
\]
where the last inequality is \(1681^3\cdot2500^{17}<26^{48}\).
The denominator of \(x(R)\) is a square, by orders in the
curve equation at a pole. For \(1\le b\le5\),
\(-25\le u\le25\) and \(\gcd(u,b)=1\), the test that
\(u^3-25ub^4\) be a nonnegative square gives exactly
\[
\begin{array}{c|l}
 b&u\\ \hline
 1& -5,-4,0,5\\
 2&25\\
 3&-5\\
 4,5&\text{none}
\end{array}
\]
These are the abscissas \(u/b^2\) of torsion points or
of \(\pm P\) translated by two-torsion. In fact adding
\((0,0)\) and \((5,0)\) to \(P\) gives abscissas
\(25/4\) and \(-5/9\). This contradicts the supposed index.

Let \(d_n\) be the full positive denominator of \(x([n]P)\).
The compact oval has \(-5\le x\le0\) and contains \(P\).
Every odd multiple stays on it, so for odd \(n>0\)
\[
       \eta n^2-c-\log5\le\log d_n\le\eta n^2+c .
\]
The model is minimal since its discriminant is \(64\cdot25^3\),
of order less than twelve at both bad primes. The reduction
of \(P\) is smooth at two and five. At two it is a nonidentity
point equal to its inverse, and at five the smooth group of
the cuspidal cubic has order five. Thus the respective orders
are two and five. Use the smooth reduction group at these
two primes as in~\cite[Chapter~VII]{AEC}. At every prime \(p\),
writing \(t_p\) for this order of \(P\), one has
\(p\mid d_n\) exactly when \(t_p\mid n\).

If \(n\ge7\) is odd and no good prime has order \(n\),
each \(p\mid d_n\) admits a prime \(\ell\mid n/t_p\).
Then both \([n/\ell]P\) and \([n]P\) reduce to \(O\).
The formal parameter \(-x/y\) has order half the
denominator exponent. Formal multiplication by \(\ell\)
raises its order by \(v_p(\ell)\), since it has linear
coefficient \(\ell\) and no quadratic term in this odd
parameter. Consequently
\[
             d_n\mid n^2\prod_{\ell\mid n,\ \ell\ {\rm prime}} d_{n/\ell}.
\]
As \(\sum_{i\ge3}i^{-2}<1/2\), logarithms would give
\[
       n^2/2<\eta n^2/2
          \le c+\log5+(2+c/\log3)\log n <5+5\log n .
\]
This fails at seven and the difference increases thereafter.

Direct reduction of \([2]P=(1681/144,-62279/1728)\)
gives order four for \(P\) at seven, order three at
thirty-seven and order two at three. At thirteen, doubling
again gives \([4]P=-P\), so the order is five. These
computations supply the two small odd orders. Searching
the good primes and testing the finite group orders now
terminates for every indicated \(n\).
At thirteen the equality \([1-n]P=T\) on reduction puts
the reduced \(T\) in a group of odd order. Thus \(T=O\)
by injectivity on two-torsion. Reduction at three gives
\(2\mid n-1\).
\end{proof}

The exact enumeration and reductions are reproduced in
\path{checks/check_orders70.py}.
\subsection{Local expansions and real arcs}
Write \(x_n,y_n\) for the coordinates of \([n]P\) and
\(z_n=x_n+4\). For odd \(n\) let \(k=(n-1)/2\). At three
we have, for \(k\ne0\),
\begin{equation}\label{eq:localorbit70}
 v_3(y_n-6)=1+v_3(k),\qquad
 \frac{y_n-6}{3^{1+v_3(k)}}\equiv
                 \frac{k}{3^{v_3(k)}}\pmod3 .
\end{equation}
Indeed \([2]P\) has formal parameter
\(t=-x_2/y_2=12\cdot1681/62279\), with \(t/3\equiv2\bmod3\).
The parameter \(t_k\) of \([2k]P\) satisfies
\(v_3(t_k)=1+v_3(k)\) and \(t_k/(kt)\equiv1\bmod3\).
This follows by multiplication by a unit and then by three
in the odd formal group law. Translation by \(P\) gives
\(y_n=6+(3x_1^2-25)t_k+O(t_k^2)\) with integral local
coefficients, since the invariant differential \(dx/(2y)\)
has leading term \(dt\) at the identity. The linear
coefficient is \(23\), proving~\eqref{eq:localorbit70}.

\par Fix \(m\ge16\) and \(r\ge1\). We need primes \(\ell\)
satisfying
\begin{equation}\label{eq:pick70}
 \ell\equiv1\bmod 10,\quad
 (\ell-1)/2\equiv3^r\bmod 3^{r+1},\quad
 z_\ell\in8\Z_2,\quad z_\ell>0,\quad |1/z_\ell-m|<1/4 .
\end{equation}
The dyadic condition follows on requiring \(\ell\equiv1\)
modulo a sufficiently large power of two. Indeed \([2]P\)
has parameter of order two at two, and repeated doubling
tends to the identity in the formal group. Choose the
power large enough for the parameter to be divisible by eight
and translate back at the smooth integral point \(P\).
These congruences together give a reduced progression. On
the compact real oval the points \([\ell]P\) for primes
in this progression are equidistributed in the translated
circle coordinate. As in \cite[Lemma~6.1]{Poonen03}, apply
Vinogradov's theorem to the irrational angle of \([2]P\)
multiplied by \((\ell-1)/2\), expanding the progression
indicator by additive characters. Each nonzero frequency
remains irrational after a rational shift. The last two
conditions cut out a nonempty open arc together with its
reflection, since \(-1<z<4\) on the interior in the
abscissa coordinate. Thus a positive proportion of primes
satisfy~\eqref{eq:pick70}.

\section{An integer completion problem}\label{sec:lit126}
Let \(\ell_1,\ell_2,\ldots\) be the consecutive primes starting
at \(11\). For a rational prime \(p\equiv1\bmod9\) put
\[
 d=v_3(p-1),\qquad
 L(p)_{ij}=v_{\ell_{(i-1)d+j}}\left(\frac{p-1}{p+1}\right)
                  \quad(1\le i,j\le d).
\]
The entries are signed integers. 
\begin{lemma}\label{lem:completion126f}
Given an integer arithmetic circuit system, one can
construct in polynomial time a partial square matrix
with prescribed entries in \(\{0,1,-1\}\) whose completion
by integers to rank at most three over \(\Q\) is equivalent
to integral solubility of the system. One may append any
number of prescribed zero rows and columns.
\end{lemma}
\begin{proof}
Use variables for the values at the gates, with equations
\(x_i+x_j=x_k\), \(x_i x_j=x_k\) and prescribed constants
in \(\{0,1,-1\}\). Larger constants use binary doubling
and addition. Prescribe the leading three by three identity
matrix. In any rank-three completion an extra row has three
coordinates in the first three columns, an extra column
has three coordinates in the first three rows, and their
intersection is the dot product. Conversely any such row
and column vectors complete the matrix by dot products.

For each variable prescribe the first coordinate of a row
to be one. Its dot product with a common column
\((0,1,-1)\) is prescribed to be zero, giving
\(R_i=(1,x_i,x_i)\). A constant can now be imposed
directly. The following vectors are forced by prescribing
all their constant entries and the indicated zero products,
in the order shown.
\[
\begin{array}{c|c|c}
 \text{type}&\text{vector}&\text{zero product with}\\ \hline
 \text{column }C_i&(-x_i,1,0)&R_i\\
 \text{column }D_i&(-x_i,0,1)&R_i\\
 \text{row }B_i&(1,1,x_i)&D_i\\
 \text{row }B'_i&(1,0,x_i)&D_i\\
 \text{column }V_i&(0,x_i,-1)&B_i\\
 \text{column }A_i&(x_i,1,-1)&B'_i
\end{array}
\]
For either gate introduce one new row with first coordinate
one and zero dot products with \(C_i,D_k\). Its coordinates
are \((1,x_i,x_k)\). Its dot product with \(A_j\) for
addition or \(V_j\) for multiplication must be zero.
This constructs the required matrix in either direction.
Zero padding makes it square and permits any larger size.
\end{proof}

\subsection{A distinguished entry}\label{sec:lit127}
Fix an effective enumeration \(W_i\), \(i\ge0\), of the
computably enumerable subsets of \(\Z\).
We specify a computably enumerable set \(\mathcal V\subseteq\Z\)
once, independently of the support. The polynomial
\[
 \pi(i,e)=\big((3i+1)^2+(3e+1)^2\big)^2+(3e+1)^2
\]
is injective on \(\Z^2\). The integer part of the square root
recovers the sum of the two squares, and the signs of the
square roots are specified modulo three. Put
\[
 h(i,e)=2\pi(i,e),\qquad
 h_i(e)=2\big(2^i(2e+1)-1\big)+1 .
\]
Their images have opposite parities, and the second encoding
is injective by the valuation at two. Let \(\mathcal V\)
consist of all
\[
     2^b(2h(i,e)+1),\qquad 2^b(2h_i(e)+1)
       \quad(b,i\ge0,\ e\in W_i).
\]
The odd part of any such integer recovers the encoding, with
its sign. The factor \(2^b\) will allow the size of the input
to be increased after all other constants have been fixed.

By the Davis--Putnam--Robinson--Matiyasevich
theorem~\cite{DPR,Mat}, there is one integer circuit system
whose soluble integer parameters are precisely \(\mathcal V\).
Use Lemma~\ref{lem:completion126f}, treating the parameter
as another variable \(z\). The row \((1,z,z)\) contains an
unprescribed occurrence of \(z\) in the second column of the
identity minor. Permute rows and columns to put that entry
at the bottom right, padding by prescribed zero rows and
columns as necessary. At a specified value \(m\) of the bottom
right entry there is an integral completion of rank at most
three precisely when \(m\in\mathcal V\). The rest of the
prescribed entries are fixed forever.

\section[Three witnesses over a rational localisation]{Three witnesses over a rational localisation from a sign test on units}
\label{sec:lit128}

We start with a ternary equation over a subring of \(\Q\). The
change of elliptic curve is important. On the new curve,
all the finite primes needed for odd prime multiples are
\(1\bmod 4\) once the two bad primes are avoided.
Consequently a unit congruent to one modulo four is positive.
A theorem on linear equations in primes supplies the converse
representation of positive elements by two units.

Use \(E_5:y^2=x^3-25x\), \(P=(-4,6)\), and
\(t_q=\operatorname{ord}(P\bmod q)\) for good primes \(q\).
For \([n]P=(x_n,y_n)\) write
\[
       j_n=(x_n+4)/144,\qquad Z_n=(y_n-6)/12.
\]
Thus the equation in these coordinates is
\begin{equation}\label{eq:ell128f}
 f(j,Z)=Z^2+Z-23j+1728j^2-20736j^3=0.
\end{equation}
For primes \(p\equiv1\bmod9\) let \(L^\circ(p)\) be \(L(p)\)
of Section~\ref{sec:lit126} with its bottom right entry
replaced by \(\lfloor 1/j_p+1/2\rfloor\). This is defined
because the only two points with \(j=0\) are \(\pm P\).
Define
\[
\begin{split}
 S_-&=\{q\text{ good}:t_q=p\text{ prime},\
  p\equiv1\bmod9,\ \operatorname{rank}_{\Q} L^\circ(p)\le3\},\\
 S_+&=S_-\cup\{q\text{ good}:q\equiv1\bmod4,\
                              \omega(t_q)\ge3\}.
\end{split}
\]
The definitions use no universal polynomial or enumeration
of programs. The matrix size is unbounded.

\begin{theorem}\label{th:lit128}
The sets \(S_-,S_+\) are recursive and have densities zero
and \(1/2\), respectively, among the rational primes. Fix
any \(S_-\subseteq S\subseteq S_+\) of density \(1/2\)
and put \(R=\Z[S^{-1}]\). There is a polynomial
\(F(m,X,u,v)\) with integer coefficients, of degree four in
\(m\), degree eight in the witnesses and total degree twelve,
which works for every such \(S\). There is an integer
polynomial \(I(i,e)\) and a computable sequence of affine
integer polynomials \(I_i(e)\) such that for all
\(i\ge0,\ e\in\Z\),
\[
    e\in W_i
    \quad\Longleftrightarrow\quad 0\in F(I_i(e),R^3)
    \quad\Longleftrightarrow\quad 0\in F(I(i,e),R^3).
\]
At both kinds of input the surface is smooth and
geometrically integral. All three coordinates are essential
under invertible affine changes. There is a real point and a
smooth integral point at every finite prime, and there is no
ordinary integer point. The \(R\)-points are Zariski dense
whenever any exist.
\end{theorem}

\subsection{A sign test with two variables}

\begin{lemma}\label{lem:unit128f}
Suppose that \(S\) consists of primes \(1\bmod4\) and omits
only \(o(N/\log N)\) such primes up to \(N\). Let \(D\)
be a positive odd integer prime to \(S\). For \(d\in R\)
with \(d\equiv2\bmod 4DR\), we have
\[
 d>0\quad\Longleftrightarrow\quad
 d=U+\frac1{UV},\qquad
 U,V\in R^\times\cap (1+4DR).
\]
In the positive case there are infinitely many distinct \(U\).
\end{lemma}

\begin{proof}
Every positive unit reduces to one modulo four. Hence the
units appearing on the right must be positive. Conversely
write \(d=A/c>0\), where \(A,c\) are positive integers,
\(c\) is supported on \(S\), and \(A\equiv2c\bmod 4D\).
Seek three primes in \(S\),
\[
             b=1+4Ds,\qquad a=c+4Dt,\qquad a'=Ab-a .
\]
These forms are pairwise nonparallel. At primes dividing
\(4D\) their residues are \(1,c,c\), all nonzero. At any
other prime we may put \(b=1\) and avoid \(0,A\) for \(a\).
On a sufficiently small closed box scaled by \(N\) around
\((s,t)=(N,AN/2)\) the values are positive and comparable
to \(N\). Enlarge the ambient box to \([-C N,C N]^2\)
with a fixed \(C>A+2\) when applying the estimate.
By the linear equations theorem in the form of
Tao and Ter\"av\"ainen~\cite[Theorem~1.6]{TT36} there are
\(\gg_{A,c,D} N^2/(\log N)^3\) prime triples before
restricting to \(S\). The local product is positive since
its factors are \(1+O(p^{-2})\) off a finite set.
Proper prime powers in the weighted count affect only
\(O_{A,c,D}(N^{3/2}\log N)\) pairs, each of weight
\(O_{A,c,D}((\log N)^3)\).

Here is the uniform estimate needed to impose the restriction.
On fixing one of the three primes to be \(q\asymp N\), the
other two have the form \(n,Aq-n\) or \(n,An-q\), ignoring
progressions. Each pair occurs for at most one \((s,t)\)
when the fixed position is specified. We give details of the
elementary upper sieve. Put \(z=N^{1/12}\), and use squarefree
\(d'\le z\) supported on \(2<p\le z,\ p\nmid A\).
At each such prime there are two forbidden classes, since
\(q>z\). Over an interval of length \(O_{A,c,D}(N)\),
the simultaneous forbidden count at a squarefree modulus
\(h\) is its length times \(g(h)=2^{\omega(h)}/h\) with
error \(O(2^{\omega(h)})\).
For weights \(\lambda_d\) on the indicated support with
\(\lambda_1=1\), majorise the sifted indicator by the
square of the sum of \(\lambda_d\) over moduli at which
all prime factors are forbidden. Its main coefficient is
\[
 \sum_{d,e}\lambda_d\lambda_e g([d,e])
 =\sum_r h(r)^{-1}\left(\sum_{r\mid d}\lambda_d g(d)\right)^2,
 \qquad h(r)=\prod_{p\mid r}\frac2{p-2}.
\]
Indeed \(1/g((d,e))=\sum_{r\mid(d,e)}1/h(r)\).
Set \(G=\sum_{r\le z}h(r)\) on the indicated support
and set the inner sum equal to \(\mu(r)h(r)/G\) by
M\"obius inversion. This gives \(\lambda_1=1\), main
coefficient \(1/G\), and \(|\lambda_d|\le1/g(d)\le d\).
The total error is \(O(z^6)\).
To see \(G\gg_A(\log z)^2\), restrict the Euler product
\(\prod_{2<p\le z^\epsilon,\ p\nmid A}(1+h(p))\)
to integers at most \(z\). Before restriction its mass is
\(\asymp_{A,\epsilon}(\log z)^2\) by Mertens' theorem.
The mean logarithm under the product weights is at most
\(2\sum_{p\le z^\epsilon}(\log p)/p=2\epsilon\log z+O(1)\).
Thus at least half the mass survives for fixed small
\(\epsilon>0\). This proves the bound \(O_{A,c,D}(N/(\log N)^2)\)
for each fixed prime. The omitted primes consequently discard
only \(o(N^2/(\log N)^3)\) triples.

With the three primes in \(S\), set
\[
              U=\frac a{cb},\qquad V=\frac{(cb)^2}{aa'} .
\]
These are units congruent to one modulo \(4D\) and give the
required identity. Discarding \(a=b\) costs \(O(N)\) pairs.
The remaining ratios \(a/b\) are distinct, as desired.
\end{proof}

\subsection{Density for the order of the point}

If \(q\) is a good odd prime and \(t_q>1\) is odd,
then the image of \(P\) is twice a point in its own
cyclic group. The duplication formula
\[
         x([2]R)=\left(\frac{x(R)^2+25}{2y(R)}\right)^2
\]
shows that \(-4\) is a square modulo \(q\). Thus
\(S_-\) and \(S_+\) are contained in the progression
\(1\bmod4\).

We prove that \(\omega(t_q)\le2\) occurs for a density-zero
set of primes in this progression. The order of the group
alone would not suffice.
Put \(K=\Q(i)\). Over \(K\) the automorphism
\((x,y)\mapsto(-x,iy)\) gives an action of \(\Z[i]\).
For a prime \(\ell\equiv1\bmod4\) its two eigenlines
on \(E_5[\ell]\) are defined over \(\F_\ell\), with distinct
eigenvalues, since the determinant of this automorphism is
one. The linear action of the absolute Galois group of \(K\)
is therefore diagonal.

For clarity we verify that the joint diagonal image on
these groups contains the full product after finitely
many primes are removed. At any degree-one prime of \(K\)
of good odd residue characteristic \(q\), let \(\pi\)
denote the Frobenius endomorphism of the reduction.
On all the indicated torsion groups with \(\ell\ne q\),
its action is
\[
       a+b[i],\qquad 2a=\operatorname{tr}(\pi),\quad
                     -2b=\operatorname{tr}([i]\pi).
\]
This follows by taking the two traces on the eigenlines.
The traces are rational integers independent of \(\ell\)
by the characteristic polynomial of an elliptic curve
endomorphism~\cite[Chapter~III]{AEC}. Taking determinants
at all such primes gives \(a^2+b^2=q\) over \(\Q\), hence
\(a,b\in\Z\) by reduction modulo four. For any finite list
of \(\ell\)'s, every prescribed tuple of invertible Gaussian
residues modulo the \(\ell\)'s is realised by a generator
of a degree-one prime ideal of \(K\), outside any specified
finite set. Indeed prescribe the invertible residue in the ray class
group of \(\Q(i)\) modulo the product of the indicated primes.
The prime ideal theorem in ray classes gives degree-one primes
in that class, since degree-two primes have zero density by norm.
A generator with the required residue exists by the definition
of ray equivalence and principality in \(\Z[i]\).
The Gaussian integer \(a+bi\) for the resulting rational
prime equals this generator or its conjugate up to one of
the four units. Consequently the joint image has index at
most eight, uniformly in the list. In the full product the
image is closed by compactness and still has index at most
eight, since any nine distinct cosets would already be
distinguished on a finite list. It is therefore open, as claimed.

For a finite list outside the exceptional primes choose
\(Q_\ell\) with \([\ell]Q_\ell=P\). On these division points
the image over \(K\) is the full product of the affine groups
with the preceding diagonal linear parts. Indeed the
translation subgroup over the joint torsion field is stable
both under all diagonals and under complex conjugation,
which exchanges the two eigenlines. A projection to a
single translation group is therefore zero or the whole
group. In the former case \(b(g)=gQ_\ell-Q_\ell\) factors
through the linear product. Comparing \(b(zg)\) and
\(b(gz)\) for the central element \(z\) acting as \(2I\)
at \(\ell\) gives \(b(g)=(g-1)b(z)\).
Thus \(Q_\ell-b(z)\) would divide \(P\) by \(\ell\)
over \(K\). Taking the trace to \(\Q\) would divide
\(2P\) by \(\ell\) over \(\Q\), contrary to
Lemma~\ref{lem:orders70}. The full translation projections
give the product since their orders are pairwise coprime.

For each \(\ell\) require the first diagonal entry to be one
and the corresponding translation component nonzero. These
events are conjugacy invariant in the indicated affine
groups and have independent probabilities \(1/\ell\) by
Chebotarev over \(K\). Outside finitely many primes for the
fixed list, the event implies that \(P\) has no
\(\ell\)-division point over the residue field, hence
\(\ell\mid t_q\) at a degree-one prime above \(q\).
The sum of the probabilities
diverges and the variance of the count is at most its
mean. Taking the prime counting limit first gives density
zero for at most two successes as the list grows.
Degree-two primes of \(K\) have negligible count by norm.
This proves the two densities in Theorem~\ref{th:lit128}.
Recursiveness follows from arithmetic in finite groups and
exact rational arithmetic on \(E_5\).

\subsection{The fixed congruences and the real interval}

Take the set \(\mathcal V\), the maps \(h,h_i\) and the fixed
partial matrix of Section~\ref{sec:lit127}.
Its dimension \(d\ge2\) and the prescribed entries outside
the bottom right corner are fixed. With the corner set to
\(m\), it has an integral completion of rank at most three
if and only if \(m\in\mathcal V\). Each other prescribed
entry is \(0,1\) or \(-1\).
To impose conditions on a multiple \([n]P\), use one good
prime \(q\) for each row of the following table, repeating
the last row for the prescribed entries at their respective
primes \(\ell\).
\[
\begin{array}{c|c|c}
 q & t_q & n\bmod t_q\\ \hline
 113279 &8&5\\
 \text{chosen}&3^{d+1}&1+3^d\\
 \text{chosen}&\ell^2&
          2,\ \ell+1,\ \ell-1\quad\text{for }0,1,-1
\end{array}
\]
The first row follows by doubling \(P\) twice modulo \(113279\),
giving a nonzero point of order two. The other primes
exist effectively by Lemma~\ref{lem:orders70}. All are
distinct and exceed five since \(t_3=2\).
Write \(D\) for their product. No prime dividing \(D\)
lies in \(S_+\). In each row the index residue is a unit
which is neither \(1\) nor \(-1\) modulo the order.
Prescribe \((j,Z)\equiv(A,B)\bmod D\) from these multiples.
In particular
\[
         (A,D)=1,\qquad (2B+1,D)=1 ,
\]
since \(j=0\) would give \(\pm P\), and \(2Z+1=0\)
would give two-torsion.

Any point with \(j,Z\in R\) satisfying these congruences
is a multiple \([n]P\) with \(n\) in the indicated classes.
In fact its rational two-torsion component vanishes by
reduction at the odd-order row \(3^{d+1}\), since the
odd subgroup intersects the reduced two-torsion trivially.
The order-eight row forces \(n\) to be odd.
If \(|n|\) were composite it would have an odd divisor
equal to a product of two primes, repetitions allowed.
A prime of that exact order is outside \(S_+\) and produces
a pole, a contradiction. The signs \(n=\pm1\) are
excluded. For \(p=|n|\) prime a good prime of order \(p\)
forces \(p\equiv1\bmod9\) and the rank test. As \(n\equiv1
\bmod3\), we have \(n=p\). It follows that \(v_3(p-1)=d\)
and all the prescribed entries of \(L^\circ(p)\) hold.

Conversely prescribe all remaining entries except the corner
by any fixed integral values. For the value \(a\ne0\) require
\[
      p\equiv \operatorname{sgn}(a)+\ell^{|a|}
                     \pmod{\ell^{|a|+1}},
\]
and use \(p\equiv2\bmod\ell\) for zero. Together with the
table these specify a reduced progression. In any nonempty
open arc of the compact real oval a positive proportion
of primes in this progression give \([p]P\) in that arc,
by the irrational rotation argument following
\eqref{eq:pick70}. Whenever the corner also agrees with
a completion of rank at most three, the resulting point
has \(j_p\in 2R,\ Z_p\in 2R\). Indeed any good prime of
a denominator of \(x_p,y_p\) has order \(p\) and is in
\(S_-\). The bad primes give no poles for \(p>5\), by
Lemma~\ref{lem:orders70}. At three, \eqref{eq:localorbit70}
gives \(v_3(y_p-6)\ge3\), and the identity
\[
  (y_p-6)(y_p+6)=(x_p+4)(23-12(x_p+4)+(x_p+4)^2)
\]
gives \(v_3(x_p+4)\ge4\), since \(x_p\equiv-4\bmod3\).
At two the formal parameter of \([2]P\) has order two.
That of \([p-1]P\) has order at least three since \(4\mid
p-1\). Translation back at the smooth integral point \(P\)
gives \(y_p\equiv6\bmod8\) and \(x_p\equiv-4\bmod8\).
The same identity then gives \(v_2(x_p+4)\ge5\).
These estimates justify the divisions by \(12\) and \(144\).

Choose a positive integer \(K>2257\) such that
\[
            W(j)=23j-Kj^2,\qquad W(A)\equiv B-2\bmod D.
\]
On the compact oval we have \(-1\le144j\le4\), and
\[
       Z-W(j)=(K-1728+20736j)j^2-Z^2\le (K+1)j^2 .
\]
On the branch through \((0,0)\) the quotient of the
left side by \(j^2\) tends to \(K-2257>0\), since
\(Z'(0)=23\). Choose a positive multiple \(M\) of \(D\)
congruent to two modulo four with \(M>16(K+1)\). For
\(m\in\Z\) write
\[
             \delta=Z-W(j)-M(mj-1)^2.
\]
Strict positivity on the oval implies \(j\ne0\) and
\(|1/j-m|<1/4\). For all sufficiently large \(|m|\)
an open arc satisfies \(\delta>0\), by taking \(j=1/m\)
on the indicated branch. The threshold is effective, for
instance by real quantifier elimination.

\subsection{The integral polynomial and the two implications}

Choose \(A'\in\Z\) with \(2A'\equiv A\bmod D\). Put
\[
  j=2(A'+DX),\qquad U=1+4Du,\qquad V=1+4Dv,\qquad
  Y=W(j)+M(mj-1)^2+U+\frac1{UV}.
\]
The polynomial of Theorem~\ref{th:lit128} is
\begin{equation}\label{eq:poly128f}
             F(m,X,u,v)=\frac{(UV)^2}{4D}\,f(j,Y).
\end{equation}
To check its coefficients, first clear \(UV\). Modulo \(D\)
we have \((j,Y)\equiv(A,B)\) as polynomial identities.
Modulo four, \(UV\equiv1\), \(j\) is even and
\(Y\equiv23j+M+2\equiv23j\), so \eqref{eq:ell128f}
vanishes identically modulo four as well. This gives
integer coefficients. The term \(M^2m^4j^4U^2V^2/(4D)\)
gives total degree twelve. At fixed \(m\) the only possible
degree-eight term in the witnesses is a scalar multiple
of \(X^4u^2v^2\) with scalar nonzero if \(Mm^2\ne K\).
This holds for every integer \(m\). In particular no
nonzero constant direction annihilates the polynomial
in characteristic zero.

For \(F=0\) with coordinates in \(R\), we have \(UV\ne0\)
since the cleared numerator equals one at \(UV=0\).
By monicity in \eqref{eq:ell128f} the rational number \(Y\)
belongs to the integrally closed ring \(R\).
Thus \(1/(UV)\in R\) and both factors are units.
They are positive by Lemma~\ref{lem:unit128f}, and
\((j,Y)\equiv(A,B)\bmod DR\). The preceding argument
now gives \((j,Y)=(j_p,Z_p)\) for a positive prime \(p\)
and in particular puts the point on the compact oval.
Strict positivity of \(U+1/(UV)\) forces the corner
of \(L^\circ(p)\) to equal \(m\). Hence \(m\in\mathcal V\).
An ordinary integer solution is impossible, since a good
prime of order \(p\) occurs in the denominator of \(x_p\).

Conversely let \(m\in\mathcal V\) exceed the threshold in
absolute value. Choose a completion at this corner and
apply the progression and arc construction above.
For each of the resulting primes set \(X=(j_p-2A')/(2D)\).
This belongs to \(R\) by the congruences at two and at \(D\).
At the elliptic point, \(\delta\) belongs to \(R\) and is
positive. The congruence defining \(W\) gives
\(\delta\equiv2\bmod DR\), and \(j_p,Z_p\in2R\) give
\(\delta\equiv2\bmod4R\) by the identity for \(Z-W(j)\).
Lemma~\ref{lem:unit128f} gives infinitely many pairs
\(U,V\) in \(1+4DR\), so the recovered \(u,v\) are in
\(R\) and solve \eqref{eq:poly128f}.
Choose one \(b\) with \(2^b\) above the threshold. As in
Section~\ref{sec:lit127}, the required input polynomials are
\(I=2^b(2h+1)\) and \(I_i=2^b(2h_i+1)\).

Over characteristic zero the whole surface is isomorphic
to the open subset of the affine elliptic curve
\eqref{eq:ell128f} times the affine \(U\)-line defined by
\(U(\delta-U)\ne0\). The inverse uses
\(V=1/(U(\delta-U))\) and the three affine substitutions.
This proves smoothness, geometric integrality and real
solubility. In the affirmative case the distinct elliptic
points occur on infinitely many fibres of the projection,
each containing infinitely many of the constructed points.
This proves Zariski density.

Finally, at any \(q\mid4D\) differentiating the polynomial
in the region where \(UV\) is invertible gives
\[
     \frac{\partial F}{\partial v}
          =\frac{8D}{V}F-U(2Y+1).
\]
Modulo \(q\) the second term is a nonzero constant by the
chosen residues, including at two. To see that a zero
exists modulo \(q\), expand about \(v=0\) with \(u=X=0\).
The numerator before division by \(4D\) is a polynomial
in \(V=1+4Dv\), so all terms of degree at least two in
\(v\) vanish modulo \(q\) after division. Hence the linear
congruence has a simple solution and Hensel lifting applies.
For \(q\nmid4D\) take \(j=Z=0\) and choose \(U\bmod q\)
outside \(0,\delta\). The displayed inverse gives integral
local coordinates. The isomorphism holds over \(\Z_q\)
on this open set and \(f_Z(0,0)=1\). This proves the last
local assertion and completes the proof.

\begin{example}
With \(D=3\), the three primes \(709,1549,2389\) form an
arithmetic progression in \(1\bmod12\). The orders of \(P\)
are \(170,370,610\), respectively. Thus they all belong to
\(S_+\), and the two units
\[
      U=\frac{709}{1549},\qquad
      V=\frac{1549^2}{709\cdot2389}
\]
give \(U+1/(UV)=2\).
As a separate check of the congruences take the order-eight
and order-twenty-seven primes \(113279,2917\) and no further
rows. With \(p=37\) one obtains
\[
    D=330434843,\quad A=148142273,\quad B=153053214,
    \qquad \left\lfloor 1/j_{37}+1/2\right\rfloor=57.
\]
Taking \(A'=239288558,\ K=33092408074,\ M=530678357858\),
the pairs of residues \((v,F_v)\) at \(m=57,\ X=u=0\)
giving simple roots are
\((1,1),(87572,86708),(1895,634)\) at \(2,113279,2917\),
respectively. These computations concern individual steps
of the proof and do not encode the universal partial matrix.
\end{example}

\section[Three witnesses of degree seven]{Three witnesses of degree seven on the same localisations}
\label{sec:tangent128f}

The square of a quadratic in the abscissa contributes the
eighth degree in \eqref{eq:poly128f}. We replace that
quadratic by a line. As the input grows, the line cuts a
short arc near the point \((j,Z)=(0,0)\). To keep the arc
short enough to recover the input, we must clear a fourth
power in the coefficients of the line. We choose the two
units in congruence classes that cancel this fourth power
before reduction at any finite prime.

\begin{theorem}\label{th:tangent128f}
For the same \(S_-,S_+\) as in Theorem~\ref{th:lit128},
there is one polynomial \(G(t,X,u,v)\) over \(\Z\) of
degree seven in the witnesses and degree at most sixteen
in \(t\), an integer polynomial \(J(i,e)\), and a
computable sequence of affine integer polynomials \(J_i(e)\)
with the following property. For every
\(S_-\subseteq S\subseteq S_+\) of relative prime density
\(1/2\), put \(R:=\Z[S^{-1}]\). For \(i\ge0,\ e\in\Z\),
\[
 e\in W_i\quad\Longleftrightarrow\quad
 0\in G(J_i(e),R^3)\quad\Longleftrightarrow\quad
 0\in G(J(i,e),R^3).
\]
For either substitution the surface is smooth and geometrically
integral, has three essential affine coordinates, and has a real
point and a smooth integral point at every finite prime.
There is no ordinary integer point. Whenever \(R\)-points
exist, they are Zariski dense.
\end{theorem}

\subsection{Recovering the input from a short arc}

We will need a prescribed congruence on the corner \(m\)
of \(L^\circ(p)\) after constructing the fixed matrix.
With \(h,h_i\) as in Section~\ref{sec:lit127}, put
\[
 B_r:=2^r\frac{r!}{2^{v_2(r!)}},\qquad
 \mathcal W:=
 \{1+B_r(2w+1): r,i\ge0,\ e\in W_i,\
                         w\in\{h(i,e),h_i(e)\}\}.
\]
An element \(m\) recovers \(r=v_2(m-1)\), then \(w\),
and then the choice of encoding and the pair \((i,e)\).
Every fixed positive integer divides \(B_r\) for all sufficiently
large \(r\). The set \(\mathcal W\) is computably enumerable.
Apply the integer circuit and partial matrix construction of
Section~\ref{sec:lit127} to this set in place of \(\mathcal V\).
Use the table in Section~\ref{sec:lit128} for the resulting
fixed matrix, and denote its congruence data by \(A,B,D,A'\)
as there. In particular \(2A'\equiv A\bmod D\).
The test on the primes defining \(S_-\) is unchanged. As before,
the congruences select positive prime multiples of \(P\) on
the compact oval among points of \eqref{eq:ell128f} over \(R\).
For any prescribed completion of the matrix, all entries except
the corner can be realised simultaneously by primes in a reduced
progression. Within it we can impose any nonempty open arc of
the oval to read the corner.

At \((0,0)\) the upper branch of \eqref{eq:ell128f} is
\[
 Z_+(j)=23j+c_2j^2+c_3j^3+c_4j^4+O(j^5),
 \qquad (c_2,c_3,c_4):=(-2257,124558,-10823717).
\]
Indeed \(c_2=-1728-23^2,\ c_3=20736-46c_2\) and
\(c_4=-46c_3-c_2^2\). Fix a prime \(C>4D+1\), and put
\begin{equation}\label{eq:line128f}
\begin{aligned}
 H(m)&:=Cm^4,\\
 a(m)&:=C(23m^4+2c_2m^3+3c_3m^2),\\
 b(m)&:=C(-c_2m^2-2c_3m)+b_0,\qquad b_0:=Cc_4-\eta .
\end{aligned}
\end{equation}
Choose \(\eta=C+r_0\) with \(2\le r_0\le4D+1\) so that
\begin{equation}\label{eq:linecrt128f}
 H(1)B-a(1)A-b(1)\equiv2\bmod D,\qquad b(1)\equiv-2\bmod4 .
\end{equation}
The Chinese remainder theorem gives exactly one such \(r_0\).
We have \(1+b_0\ne0,\ C\nmid1+b_0\) and \(1<\eta/C<2\).
Write \(H,a,b\) for the values at \(m\). The quantity
to represent by two units will be
\[
                   \delta:=HZ-aj-b .
\]
The slope \(a/H\) is the derivative of the cubic Taylor
polynomial at \(1/m\). Its omission of the fourth-order term
ensures that \(H\mid a^2\).

\begin{lemma}\label{lem:tangent128f}
For all sufficiently large \(|m|\), the part of the compact
oval with \(\delta>0\) contains an open arc and satisfies
\(j\ne0,\ |1/j-m|<1/4\). The threshold is effective.
\end{lemma}
\begin{proof}
At \(j=1/m\) on the upper branch we have
\(\delta/C=\eta/C+O(1/|m|)\). Conversely on the whole oval
\[
 Z-23j=(-1728+20736j)j^2-Z^2\le-1152j^2-Z^2
\]
since \(j\le1/36\). Put \(s:=mj\). For \(\delta>0\),
substitution and division by \(Cm^2\) give
\[
 1152s^2+m^2Z^2\le O(1+|s|).
\]
Thus \(s\) is bounded, and \(Z\) tends to zero, so we may
use the upper branch for all sufficiently large \(|m|\).
On this bounded range the expansion gives
\[
 \frac{\delta}{C}
 =\big(c_2m^2+c_3m(s+2)\big)(s-1)^2+
     c_4(s^4-1)+\frac{\eta}{C}+O(|m|^{-1}).
\]
Since \(c_2<0\), positivity forces \(s=1+O(1/|m|)\).
Substitution back yields
\(2257m^2(s-1)^2\le\eta/C+O(|m|^{-1})\).
As \(|1/j-m|=|m(s-1)/s|\), the conclusion follows
from \(\sqrt{2/2257}<1/4\). An integer threshold may be
found by real quantifier elimination using the oval
\(-1\le144j\le4\) and the original polynomial inequalities.
\end{proof}

\subsection{Cancelling the denominator of the line}

We choose a positive multiple \(L\) of \(4D\) and a polynomial
\(V_0(t,j)\) over \(\Z\), affine in \(j\) and of degree at
most four in \(t\). With \(m:=1+Lt\) we require the
coefficientwise congruences
\begin{equation}\label{eq:cancel128f}
 V_0\equiv1\bmod4D,\qquad
              1+V_0(1+aj+b)\equiv0\bmod H .
\end{equation}
Here the second congruence means divisibility in \(\Z[t,j]\).
To construct \(V_0\), first work in \(\Q[m]/(m^4)\).
Since \(1+b_0\ne0\) and \(a^2=0\) there, the polynomial
\[
                     -(1+b)^{-1}+a(1+b)^{-2}j
\]
is a negative inverse of \(1+aj+b\). Lift each coefficient
to degree at most three in \(m\) and add a rational multiple
of \(m^4\) to each. This lets us prescribe its value at
\(m=1\). Choose the resulting affine polynomial \(V_*(1,j)\)
over \(\Z\) congruent to one modulo \(4D\) and to
\(-(1+b_0)^{-1}\) modulo \(C\). This is possible since
\(C\nmid 1+b_0\). Then
\[
          V_*(m,j),\qquad
          \frac{1+V_*(m,j)(1+aj+b)}{Cm^4}
\]
are in \(\Q[m,j]\) and have integral coefficients in \(j\)
at \(m=1\). The latter integrality follows from
\(a(1)\equiv0,\ b(1)\equiv b_0\bmod C\).
Take \(L\) to be \(4D\) times a common denominator of the two
polynomials. Expanding at \(m=1\) proves
\eqref{eq:cancel128f} with \(V_0(t,j):=V_*(1+Lt,j)\).

Put
\[
 \begin{aligned}
 j&:=2(A'+DX),& U&:=1+4DHu,& V&:=V_0(t,j)+4DHv,\\
 P_0&:=UV,& N&:=\frac{1+P_0(aj+b+U)}H .
 \end{aligned}
\]
Then \(N\in\Z[t,X,u,v]\) by \eqref{eq:cancel128f}.
Our polynomial is
\begin{equation}\label{eq:sept128f}
 G(t,X,u,v):=\frac{N^2+NP_0+P_0^2f(j,0)}{4D},
\end{equation}
where \(f\) is as in \eqref{eq:ell128f}.
Indeed \(H\equiv C\bmod4D\) is invertible modulo \(4D\)
and \(P_0\equiv1\bmod4D\). Thus \(N\equiv B\bmod D\)
by \eqref{eq:linecrt128f}. Modulo four, \(b\equiv-2\),
\(j\) is even and \(a\equiv H\bmod2\) since \(c_3\) is even.
Thus \(N\equiv j\bmod4\). Both congruences hold coefficientwise
and imply that \(G\) has integral coefficients.
In the input \(t\), \(P_0,N\) both have degree at most eight,
the latter by division by \(H\). In the witnesses they have
degrees at most two and three respectively. For fixed integer
\(t\) the degree-seven part comes entirely from the product
\(-20736P_0^2j^3/(4D)\). It is a nonzero multiple of a product
of powers of three independent linear forms, since the affine
coordinates \(j,U,V\) are independent and \(m\ne0\).
This proves the degree and essentiality assertions.

\begin{proof}[Proof of Theorem~\ref{th:tangent128f}]
At any zero over \(R\), \(P_0\ne0\) since
\(HN=1+P_0(aj+b+U)\). Set \(Z:=N/P_0\). Equation
\eqref{eq:sept128f} gives \(f(j,Z)=0\), whence \(Z\in R\)
by monicity and integral closedness. Thus
\[
                   HZ-aj-b=U+1/(UV).
\]
Both \(U,V\) are units, positive since both are one modulo
four. The preceding congruences give \((j,Z)\equiv(A,B)\bmod DR\).
By the order argument in Section~\ref{sec:lit128}, this point
comes from \([p]P\) for a positive prime \(p\) passing the
matrix test. The abscissa has a pole at a good prime of order
\(p\), excluding ordinary integer witnesses. For \(|m|\)
above the threshold, Lemma~\ref{lem:tangent128f} gives the
corner \(m\), so \(m\in\mathcal W\).

Conversely take such an \(m\in\mathcal W\) with
\(m\equiv1\bmod L\). Complete the matrix and choose primes
in the corresponding progression on the open arc of
Lemma~\ref{lem:tangent128f}. As in Section~\ref{sec:lit128}
there are infinitely many such primes, and each gives
\(j,Z\in2R,\ X=(j-2A')/(2D)\in R\).
Here \(\delta>0\) and \(\delta\equiv2\bmod4DR\)
by \eqref{eq:linecrt128f} and \(Z\equiv j\bmod4R\),
the latter following from \eqref{eq:ell128f}.

We detail how to choose the units with the extra congruences.
Let \(H'\) be the part of \(H\) supported outside \(S\), so
\(H'R=HR\) and \((H',4D)=1\). Modulo \(H'R\),
\(\delta-1\equiv-(1+aj+b)\) is invertible with inverse
\(V_0(t,j)\) by \eqref{eq:cancel128f}. Modulo \(4DR\)
both \(\delta-1\) and \(V_0\) are one. Put \(Q:=4DH'\).
Write \(\delta=A_1/c>0\) with \(c>0\) supported on \(S\).
Use the three prime forms from Lemma~\ref{lem:unit128f},
now with
\[
       b_1:=1+Qs,\qquad a_1:=c+Qw,\qquad a_2:=A_1b_1-a_1 .
\]
At primes of \(Q\) the residues \(1,c,A_1-c\) are all units.
Away from \(Q\) the same local test applies, and all three
forms are one modulo four. The prime count and upper sieve
in that lemma therefore give infinitely many distinct ratios
\(a_1/b_1\) with the three primes in \(S\).
Taking \(U:=a_1/(cb_1)\) and \(V:=(cb_1)^2/(a_1a_2)\)
gives \(\delta=U+1/(UV)\) with
\[
 U\equiv1,\qquad
 V\equiv c/(A_1-c)\equiv V_0(t,j)\pmod{QR}.
\]
Consequently \(u,v\in R\) exist as required.
Choose one \(r\) with \(L\mid B_r\) and \(B_r-1\) above
the threshold. The asserted inputs are
\[
       J(i,e):=(B_r/L)(2h(i,e)+1),\qquad
       J_i(e):=(B_r/L)(2h_i(e)+1).
\]
The definition of \(\mathcal W\) proves both equivalences.

Over characteristic zero, \eqref{eq:sept128f} is isomorphic
to the open set \(U(\delta-U)\ne0\) of \(f(j,Z)=0\)
times the \(U\)-line, using \(V=1/(U(\delta-U))\).
This proves the geometric assertions and gives real points.
Infinitely many distinct elliptic points with infinitely
many lifts each give density in every affirmative case.

At a finite prime \(q\nmid4DH\) this isomorphism works over
\(\Z_q\), so take \(j=Z=0\) and \(U\bmod q\) outside
\(0,\delta\). For \(q\mid4DH\), \(P_0\) is a unit for
all integral arguments, by \eqref{eq:cancel128f}. On this
open set differentiation gives
\[
       G_v=\frac{8DH}{V}G-U(2Z+1),\qquad Z=N/P_0 .
\]
When \(q\mid4D\) this derivative is a nonzero constant
modulo \(q\) by the residues of \(Z\). At fixed \(X,u\)
the polynomial \(N\) is affine in \(v\) with slope
\(4DU(aj+b+U)\), and \(P_0\) has slope \(4DHU\).
Thus the quadratic coefficient of \(G\) in \(v\) vanishes
modulo \(q\). The linear congruence has a simple root.
When \(q\mid H\), take \(j=0,\ u=0\) modulo \(q\).
Here \(N\) has nonzero slope \(4D(1+b)\) by
\eqref{eq:cancel128f}. Choose \(v\) to give \(N=0\)
modulo \(q\), hence \(G=0\) and \(G_v=-1\) there.
Hensel lifting completes the proof.
\end{proof}

\section[The cost of testing a sign]{Sparse supports and the cost of testing a sign}
\label{sec:sparse128}

The three-prime argument needs many primes to establish
existence. After that argument a single thin list of primes
suffices for every congruence used in the sign test.

\begin{theorem}\label{th:sparse128}
There is a recursive \(T\subset S_+\setminus S_-\) with
\(\sum_{q\in T}q^{-s}<\infty\) for every real \(s>0\)
such that all the representation and geometry assertions
of Theorem~\ref{th:lit128} hold without change for every
\[
                    S_-\cup T\subseteq S\subseteq S_+ .
\]
In particular both endpoints are recursive, with relative
densities zero and one half. The same construction gives
recursive intermediate supports of every computable
relative density in \([0,1/2]\).
\end{theorem}
\begin{proof}
We show a slightly more flexible assertion. For any positive
\(A,c\) with \(c\) supported on \(S\), and any modulus
\(Q\) divisible by four and prime to \(c\), let \(u_0\)
satisfy
\[
 u_0\equiv1\bmod4,\qquad A\equiv2c\bmod4,\qquad
                 (u_0(A-cu_0),Q)=1 .
\]
Then \(d=A/c\) has infinitely many distinct representations
\(d=U+1/(UV)\) by positive units with
\[
 U\equiv u_0,\qquad
 V\equiv c\big(u_0(A-cu_0)\big)^{-1}\pmod {QR}.
\]
Here \(R=\Z[S^{-1}]\). The assertion permits primes of \(S\)
in \(Q\) provided they do not divide \(c\). Alternatively one
may first delete all inverted factors of \(Q\).

Enumerate all positive integer data \(A,c,Q,u_0\) satisfying
the displayed elementary conditions, \(c\equiv1\bmod4\)
and \((Q,c)=1\), repeating each tuple infinitely often.
No support test on \(c\) is needed for this enumeration.
Take
\[
            b=1+Qs,\qquad a=cu_0+Qt,\qquad a'=Ab-a .
\]
These forms have nonzero residues at the primes of \(Q\).
At any other prime we may take \(b=1\) and avoid \(0,A\)
for \(a\). All three values are one modulo four.
The proof of Lemma~\ref{lem:unit128f} therefore supplies
arbitrarily large distinct prime values simultaneously in
\(S_+\setminus S_-\), which omits only a zero-density subset
of the primes one modulo four. The equalities between any
two values cost only \(O(N)\) pairs in the box there.
At step \(i\ge1\) take one such triple with all entries
above \(2^{i^2}\) and all earlier entries, searching by
increasing boxes and then lexicographically. Put all three
primes in \(T\). This algorithm terminates at each step,
and the increasing lower bounds give recursiveness and
the asserted convergence. The formulas
\(U=a/(cb), V=(cb)^2/(aa')\) give the stated congruences.
For fixed data, the ratios \(a/b\) are distinct at successive
choices. Taking \(Q=4D,\ u_0=1,\ d\equiv2\bmod4DR\)
now gives exactly the required lift in Theorem~\ref{th:lit128}.
Its converse uses only the restriction on prime residues
and the upper support.

Finally enumerate \(S_+\setminus(S_-\cup T)\) in increasing
order. For a prescribed computable density \(\alpha\)
retain its \(n\)-th member if the number previously retained
is less than \(2n\alpha_n\), where \(\alpha_n\) is a rational
approximation to \(\alpha\) within \(1/n\). The retained
count is \(2n\alpha+O(1)\) by induction. Adjoin the lower
endpoint. This gives the claimed density.
\end{proof}

\subsection{Why the sign test needs two auxiliary variables}

For the supports just constructed, positivity on
\(d\in 2+4DR\) is expressed by a single equation in two
auxiliary variables. Indeed
\[
 (d-U)UV=1,\qquad U=1+4Du,\qquad V=1+4Dv
\]
forces both factors to be units. The next statement gives
a quantitative obstruction to reducing this test to one
auxiliary variable. It also covers rings in which no
algorithm for testing membership is assumed.

\begin{theorem}\label{th:one128}
Let \(R\) be a unital subring of a number field, \(K\)
its fraction field and \(H(t,y)\in K[t,y]\) nonzero.
On any nonconstant integral arithmetic progression
\(\mathcal P\) put
\[
           I=\{t\in\mathcal P:\exists y\in R,\ H(t,y)=0\}.
\]
If \(\mathcal P\setminus I\) is infinite, then through each
of its points outside a finite set there is a subprogression
\(\mathcal P'\) of \(\mathcal P\) such that for every
\(\epsilon>0\)
\[
            \#(I\cap\mathcal P'\cap[-X,X])
                  \ll_{H,K,\epsilon} X^{1/2+\epsilon}.
\]
In particular one such witness cannot test positivity even
on the ordinary integers of \(2+4DR\).
\end{theorem}

\begin{proof}
Discard a finite set of parameters so that the squarefree
part over \(K(t)\) specialises with the same roots and
degree and remains separable. If there is no dependence
on \(y\), the assertion is immediate. Let \(r_1,\ldots,r_s\)
be the roots in \(K(t)\) and omit their poles.

For each remaining \(t_0\in\mathcal P\setminus I\), each
\(r_i(t_0)\) lies outside \(R\). The additive group \(R\)
contains a full lattice in \(K\). Indeed its rational span
is a finite-dimensional domain over \(\Q\), hence is \(K\).
For \(x\in K\setminus R\) there is a prime \(q\) with
\(x\notin R\otimes_\Z\Z_q\) in \(K\otimes_\Q\Q_q\).
To see this, \(x+R\) generates a nonzero finite cyclic
subgroup of \(K/R\). Tensor with \(\Z_q\) for a prime
dividing its order and use flatness. The resulting local
subgroup contains an open lattice, hence is both open and
closed. Continuity thus excludes each \(r_i(t)\) on a
congruence class through \(t_0\). Intersecting these classes
gives \(\mathcal P'\).

We explain why all further specialisations with a root in
\(K\) cost \(O_{H,K,\epsilon}(X^{1/2+\epsilon})\), even
before restriction to this progression. Express \(y\) in a
fixed rational basis of \(K\), equate the coordinates of
the squarefree equation to zero and work over \(\Q(t)\).
Over an algebraic closure the resulting system is a product
of the separate conjugate equations, by the invertible
matrix of embeddings. It therefore defines a finite reduced
scheme. A rational linear combination of the coordinates
separates all its geometric points, by avoiding finitely many
proper subspaces. Its characteristic polynomial in the
coordinate algebra is separable, and each coordinate is a
polynomial in this element by interpolation and descent.
These identities, the characteristic polynomial relation
and the inverse substitutions specialise away from finitely
many parameters by clearing denominators. Linear factors
over \(\Q(t)\) give exactly the roots \(r_i\).
Any other solution in \(K\) gives a rational root of a
specialisation of a fixed irreducible polynomial of degree
at least two in the separating element. Clear denominators
and take primitive parts. Corollary~2 of Castillo and
Dietmann~\cite{CD84} bounds the number of such reducible
specialisations by the stated estimate, since an intransitive
subgroup of the transitive generic group has index at least
two. The finite omissions do not affect the estimate.
\end{proof}

This proves optimality for the separate sign test. It gives
no lower bound of three on the number of witnesses for a
different representation of an enumerable set. In particular
the arguments supplied by an elliptic curve may occupy only
a thin subset of the progression used here.

\section[A cubic field with one real place]{Three witnesses and a binary reduction in a cubic field with one real place}
\label{sec:cubic128}
Let \(\theta^3+2\theta-1=0\), with \(0<\theta<1\),
and let \(K=\Q(\theta)\). The following computation allows
the same integer polynomials to be used over many rings in
this field. The real place controls signs, while the two
dyadic places have different roles in the descent.

\begin{theorem}\label{th:ext128}
Let \(S_-,S_+\) be the two sets of
Section~\ref{sec:lit128}. Suppose \(S_-\subseteq S\subseteq S_+\)
and either \(S\) has relative prime density \(1/2\) or
\(T\subseteq S\) for the list of Theorem~\ref{th:sparse128}.
For every intermediate ring
\[
           \Z[S^{-1}]\subseteq R\subseteq\mathcal O_K[S_+^{-1}]
\]
the representations of Theorems~\ref{th:lit128}
and~\ref{th:tangent128f} hold, with the very same polynomials
and the same integer inputs. Every affirmative surface has
a Zariski dense set of points already over \(\Z[S^{-1}]\).
None of the input surfaces has a point over \(\mathcal O_K\).
\end{theorem}

\begin{lemma}\label{lem:descent128}
For \(E_5:y^2=x^3-25x\) we have \(E_5(K)=E_5(\Q)\).
\end{lemma}
\begin{proof}
The defining cubic is irreducible by the rational root
test and has squarefree discriminant \(-59\). Thus
\(\mathcal O_K=\Z[\theta]\). The Minkowski bound
\((4/\pi)(6/27)\sqrt{59}<3\) and the factorisation of
the cubic modulo two show that the class group is trivial.
Indeed two has one prime of degree one, generated by
\(1-\theta\) of norm two, and one of degree two, generated by
\[
                    \alpha=2/(1-\theta)=3+\theta+\theta^2 .
\]
Five is inert by reduction of the cubic. At the degree-one
dyadic place \(\theta\equiv3\bmod8\) by Hensel's lemma,
and \(\alpha\equiv7\bmod8\). The unit \(\theta\) has norm
one and is not a square. By the unit theorem the unit
square classes are represented by \(\pm1,\pm\theta\).

The roots \(2\bmod11\) and \(11\bmod13\) give good places
of degree one. Counting the solutions of \(y^2=x^3-25x\)
including infinity gives group orders \(12,20\) respectively.
By injectivity on prime-to-residue-characteristic torsion
\cite[Chapter~VII]{AEC}, using the other place for each
of \(11,13\), the torsion order divides four. The full
two-torsion is rational.

Let \(B\) be the kernel of the sum of the three embeddings
on \(E_5(K)\), with values in \(E_5(\Q)\). It contains
no nonzero rational point, since the trace there is
multiplication by three. For \(Q=(x,y)\in B\setminus\{O\}\)
the three distinct conjugates are collinear by the group law.
The line is rational and nonvertical, say \(Y=rX+s\).
Indeed a vertical line cannot contain three distinct
affine points. Also \(x\) has degree three since otherwise
\(y\) would be rational. Evaluating
\(X^3-25X-(rX+s)^2\) at the three roots \(e=0,5,-5\)
of the original cubic gives
\[
             N_{K/\Q}(x-e)=(re+s)^2\ne0 .
\]
Hence \(x,x-5,x+5\) are all positive at the unique real
embedding. Away from two and five the three valuations
are even, by their pairwise differences when \(x\) is
integral and by the equation at a pole. At five this
follows from the norms and inertness. At both dyadic
places the valuation of \(x\) is even by the equation.
The degree-one dyadic valuations of \(x\pm5\) are even
by the norms. Consequently, writing brackets for square
classes in \(K^\times\), we have
\[
 [x]=[\theta]^a,\qquad
 [x-5]=[\theta]^b[\alpha]^c,\qquad a,b,c\in\{0,1\}.
\]

At the degree-one place \(x\) cannot be a unit, since
then \(x\pm5\) would both have positive even valuations
and differ by ten. At positive valuation \(x^2-25\equiv-1
\bmod8\), forcing the class of \(x\) to be that of
\(-1\), impossible. At negative valuation \(1-25/x^2\equiv
1\bmod8\), so \(x\) is a local square, giving \(a=0\).
Moreover \((x-5)/x\equiv1\bmod4\), giving \(b=c\).

If \(b=c=1\), at the degree-two dyadic place both \(x-5\)
and \(x+5\) have odd valuation, by the equation and \(a=0\).
As \(x\) is a square it can have neither a pole nor positive
valuation here. The residues force \(x\equiv1\bmod2\),
so a square root is one modulo two and \(x\equiv1\bmod4\).
Thus \(x-5\) has valuation at least three and
\((x+5)/2\equiv1\bmod4\). But its class is that of
\(\theta\alpha/2=\theta/(1-\theta)\). At this place
\[
         (\theta+1)(\theta^2-\theta-1)=-4\theta
\]
and \(\theta+1\) is a unit. Hence
\(\theta/(1-\theta)\equiv-\theta^2\bmod4\), which is
not a square modulo four. Indeed any square root of
\(-1\) would reduce to one modulo two and have square one
modulo four. This contradiction proves \(a=b=c=0\).

The full two-descent criterion now gives \(Q=2Q'\) in
\(E_5(K)\). Explicitly take square roots \(r_i\) of
\(x-e_i\) with product \(-y\), let \(s_1,s_2\) be their
first two elementary symmetric functions and use
\(Q'=(x+s_2,-y-s_1s_2)\), as follows by the tangent law.
The trace of \(Q'\) is rational two-torsion, so subtracting
it from \(Q'\) gives a half in \(B\). Thus \(B=2B\).
This finitely generated group has no nonzero torsion
and must vanish. For any \(Q\in E_5(K)\) we obtain
\(3Q=\operatorname{Tr}(Q)\) by applying the conclusion
to \(3Q-\operatorname{Tr}(Q)\). The cubic has three simple roots \(8,12,14\bmod17\).
Two distinct embeddings of \(K\) into \(\Q_{17}\) give
images of \(Q\) whose difference is killed by three.
It must vanish, since the group over \(\F_{17}\) has
order twenty by direct counting, and reduction is injective
on three-torsion. A nonrational coordinate would generate
the cubic field and distinguish the embeddings. Thus
\(Q\) is rational.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:ext128}]
For the lower ring the degree-eight case follows from
Theorems~\ref{th:lit128} and~\ref{th:sparse128}.
In degree seven the only further requirement is the
congruence on \(V\) in the proof of Theorem~\ref{th:tangent128f}.
When \(T\subseteq S\), take \(Q=4DH'\), \(u_0=1\)
and \(A/c=\delta\) in the proof of Theorem~\ref{th:sparse128}.
Its coprimality condition follows from~\eqref{eq:cancel128f}.
This gives both congruences and the same density of points.

For the upper ring put \(\mathcal A=\mathcal O_K[S_+^{-1}]\).
In either construction the elliptic ordinate is integral over
\(\mathcal A\) by the monic equation, hence belongs to it.
Both elliptic coordinates are rational by Lemma~\ref{lem:descent128},
so they belong to \(\Z[S_+^{-1}]\). All required rational
congruences descend since \(n\mathcal A\cap\Q=n\Z[S_+^{-1}]\)
for \(n\ne0\). In both proofs \(U,V\) are units of
\(\mathcal A\) congruent to one modulo four. Their norms
are rational \(S_+\)-units congruent to one modulo four
by the multiplication determinant. As every prime of \(S_+\)
is one modulo four, both norms are positive. The complex
embeddings contribute positive factors, so both units are
positive at the real embedding. The decoding in the preceding
sections now applies verbatim. An integral point over
\(\mathcal O_K\) would have integral \(j\), contrary to
the forced rational pole. The lower and upper conclusions
pass to every intermediate ring.
\end{proof}

\begin{theorem}\label{th:bin128}
For all rings
\(\Z[S_-^{-1}]\subseteq R\subseteq\mathcal O_K[S_+^{-1}]\)
there is a simultaneous polynomial-time reduction of
solubility of integer circuit systems to one equation in
two variables over \(R\). The equation has integer coefficients
and a smooth projective cubic closure. It has a real point
and a smooth integral point at every finite rational prime.
All \(R\)-points are rational and none is integral over
\(\Z\). Every affirmative input gives infinitely many points
with pairwise coprime nontrivial common denominators.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:completion126f} to the given circuit,
adding a free variable \(z\) absent from its equations.
Move its entry to the corner as in Section~\ref{sec:lit127}.
The new dimension \(d\ge2\) is polynomial in the circuit size.
Any solution allows the corner to equal \(50\), since \(z\)
is free. The interval giving this value for
\(\lfloor1/j+1/2\rfloor\) contains an arc of the compact
oval, as \(j=1/50\) is an interior abscissa.

We construct coprime moduli for the two coordinates \((j,Z)\).
Use the order-eight prime of Section~\ref{sec:lit128}
and the index \(5\bmod8\). Also use a fixed prime of order
nine, requiring reduction to \(P\). This kills the torsion
component, and both primes lie outside \(S_+\). For each
prescribed matrix entry indexed by \(\ell\), take the
positive square root of the reduced denominator of
\(x([\ell^2]P)\). Keep the full powers of primes of exact
order \(\ell^2\) by repeatedly dividing the modulus by
its gcd with the denominator of \(x([\ell]P)\) until this
gcd is one. The retained modulus exceeds one by
Lemma~\ref{lem:orders70}. Indeed the bad orders are two
and five, and the order at three is two. All retained
primes lie outside \(S_+\). Prescribe the residues of
the multiple with index \(2,\ell+1,\ell-1\) as appropriate.
Necessity follows by reduction at one retained prime.
Sufficiency at the full powers follows because the order
of the formal parameter of \([\ell^2]P\) equals half the
denominator valuation. Thus a multiple of \(\ell^2\)
added to the index does not change those residues.

For the dimension we must avoid computing the coordinates
of an exponentially large multiple. Use the modulus
\(3^{d+1}\) with residues
\[
                 Z\equiv3^d,\qquad j\equiv-3^d .
\]
They satisfy~\eqref{eq:ell128f}. For odd \(n\),
\eqref{eq:localorbit70} shows that the first congruence
is equivalent to
\((n-1)/2\equiv3^d\bmod3^{d+1}\). Indeed the normalising
denominator of \(Z\) is \(12\), with \(12/3\equiv1\bmod3\).
The identity for \(x_n+4\) in Section~\ref{sec:lit128}
then gives \(v_3(j_n)\ge d\). The curve equation gives the
stated residue of \(j_n\). This condition is compatible
with the order-nine row and gives \(v_3(n-1)=d\).

Combine by the Chinese remainder theorem to obtain
\(A,B\bmod D\), and output
\[
                    f(A+DX,B+DY)/D=0.
\]
The reverse argument of Section~\ref{sec:lit128} applies
over the upper ring by Lemma~\ref{lem:descent128}. Both
coordinates of any solution are rational, and the
noninverted primes enforce the congruences. The index is
a positive prime \(p\) passing the rank test, and the
prescribed matrix is completable. Conversely choose a
completion with corner \(50\), realise its other entries
by a reduced progression and impose the open arc above.
There are infinitely many such primes. Each supplies
a solution in the lower ring, as the divisibilities at
\(D\) hold to full precision. Its denominator primes are
exactly those of order \(p\), a nonempty set disjoint
from the corresponding set for any other index.
In particular none of the solutions can be an algebraic
integer pair.

At each prime dividing \(D\) the prescribed residues
are smooth on \(f=0\), including the point \((0,0)\)
modulo three. Lift the residues at the specified precision
and apply the inverse change of variables. The gradient
of the output is the gradient of \(f\) at that point.
At other primes and over the reals use \((0,0)\) on
\(f=0\). The projective change of coordinates is invertible
over \(\Q\). Finally, all variable indices used in actual
coordinate calculations are at most \(\ell^2\) for primes
of polynomial size. The canonical height bound in
Lemma~\ref{lem:orders70} gives polynomial bit size. The
gcd loop takes at most the bit length of its initial modulus
many divisions. The modulus at three has \(O(d)\) bits,
so the entire reduction has polynomial bit cost.
\end{proof}

Unlike a single polynomial in the input, this binary
construction changes the moduli with the circuit.
Neither construction proves undecidability over the full
number field or over its ring of integers.

\subsection{A quintic field with one real place}
\label{subsec:quintic128f}

Let \(\xi\) be a root of \(g(T):=T^5-3T^3+2T+1\) and
put \(F:=\Q(\xi)\). Here two is inert, so the comparison
between the two dyadic places of the cubic field is unavailable.
Instead we use the residues of all the global unit square
classes in the single dyadic completion.

\begin{theorem}\label{th:quintic128f}
Theorems~\ref{th:ext128} and~\ref{th:bin128} also hold with
\(K\) replaced by \(F\), with the same polynomials, reduction
and sets of inverted primes.
\end{theorem}
\begin{proof}
Modulo each of two and five the quintic has no linear or
quadratic factor, as one sees by trial division by the monic
polynomials of these degrees. Its discriminant is the prime
\(1609\). Thus \(\mathcal O_F=\Z[\xi]\) and both primes
are inert. There is a unique real embedding. Indeed
\(g(T)-1=T(T^2-1)(T^2-2)\) is strictly increasing from
\(-\infty\) to zero for \(T\le-\sqrt2\). On \([-1,0]\)
its absolute value is at most \(4/(3\sqrt3)\), and on
\([1,\sqrt2]\) at most \(\sqrt2/4\). It is nonnegative
on the remaining intervals. The Minkowski bound
\((4/\pi)^2(120/3125)\sqrt{1609}<3\) implies class number
one, since there is no ideal of norm two.

For the dyadic calculation write \(A:=\mathcal O_F/4\mathcal O_F\).
For \(u\in A^\times\) define
\[
       \gamma(u):=(u^{31}-1)/2\bmod2\ \in\F_{32}.
\]
This is well defined, since the residue field has \(31\)
nonzero elements. It is additive on products and kills squares.
Encode \(\sum_{i=0}^4 a_i\bar\xi^i\) by
\(\sum_{i=0}^4 2^ia_i\) for \(a_i\in\{0,1\}\).
Reduction using \(g\) gives
\[
       \gamma(-1)=1,\qquad \gamma(\xi)=19,\qquad
       \gamma(\xi-1)=25 .
\]
These three elements are independent over \(\F_2\).
The global units modulo squares have order eight by the unit
theorem, so \(\gamma\) identifies their classes with
\(W:=\{0,1,10,11,18,19,24,25\}\).
For use below we give the complete finite check. Starting
with \(a=\sum_{i=0}^4 a_i\xi^i\) for \(0\le a_i\le3\), put
\(b:=a-5,\ c:=a+5\) in \(A\). The counts after imposing
each successive condition are
\[
\begin{array}{lr}
\text{all five coefficients}&1024\\
a,b,c\in A^\times&960\\
\gamma(a)\in W&240\\
\gamma(b)\in W&72\\
\gamma(abc)=0&0 .
\end{array}
\]
To reproduce these counts test for a unit by looking for an
odd coefficient. To evaluate \(\gamma(u)\), start at \(v=u\)
and repeat \(v\gets uv^2\) four times, reducing powers by
\(\xi^5=3\xi^3-2\xi-1\) and coefficients modulo four.
Read off the bits of \((v-1)/2\). The script
\path{verification128/quintic128.py} performs these operations.

We prove \(E_5(F)=E_5(\Q)\). Use the full two-descent of
Lemma~\ref{lem:orders70} with roots \(0,5,-5\).
The first two square classes at \((0,0)\) and \((5,0)\)
have respective valuation parities \((0,1),(1,0)\)
at five. Thus, translating by two-torsion, we may assume
that \(x,x-5\) have even valuations at five. Among the
two-torsion this leaves only the identity, which we put
aside. At a pole the order of \(x\) is even by the equation.
Outside two and five all three factors have even valuations
by their pairwise differences. At two the valuation of \(x\)
is even since, if positive, \(x\pm5\) are units. Hence
\(x\) has the square class of a global unit.

The ratio \((x-5)/x\) has square class \(2^e\epsilon\)
for \(e\in\{0,1\}\) and a global unit \(\epsilon\) positive
in the real embedding, by class number one and the real
locus of the curve. Its residue at five is one, since
\(v_5(x)>0\) would force \(v_5(x-5)=1\).
The norm of \(\epsilon\) is one, so its residue at five
is a square. Indeed its finite field norm to \(\F_5\) is
one, and the quadratic character is obtained by composing
the norm with the quadratic character on \(\F_5\).
Two stays nonsquare in the odd degree residue extension.
Thus \(e=0\), and all three classes are represented by units.

If \(v_2(x)<0\), remove the common even power of two
from \(x,x-5,x+5\). The resulting units agree modulo four.
Their product is a square, so their three equal images
under \(\gamma\) are zero. This gives the trivial global
classes by injectivity on unit classes. If \(v_2(x)>0\),
then \(x-5\equiv-1,\ x+5\equiv1\bmod4\), so the first
two classes are both those of \(-1\).
If \(v_2(x)=0\), both \(x-5,x+5\) are units as well.
Otherwise both valuations would be positive and even,
although their difference is ten. The last line of the
finite check rules out this case. We have at most two
normalised pairs of classes. Restoring the four translations
gives at most eight classes in \(E_5(F)/2E_5(F)\), hence
rank at most one. The point \(P\) gives rank one.

The primes \(11,13\) have roots \(5,9\) and \(2,3\)
respectively in the reduction of \(g\). The group orders
\(12,20\) at the corresponding degree-one places again
give precisely rational two-torsion as the torsion subgroup.
The trace on \(E_5(F)\) is injective, since it is multiplication
by five on the rank-one rational subgroup and on all torsion.
Thus \(5Q=\operatorname{Tr}(Q)\) for \(Q\in E_5(F)\).
The two embeddings into \(\Q_{11}\) send \(Q\) to points
whose difference is killed by five. This difference vanishes
since \(5\nmid12\) and reduction is injective on five-torsion.
Any irrational coordinate generates \(F\) by its prime degree
and would distinguish the embeddings. Therefore \(Q\) is rational.

The two transfers in the statement now follow from the same
proofs. The elliptic coordinates are rational, and positivity
of the norm of a unit implies positivity at the unique real
place because the other four embeddings occur in conjugate pairs.
\end{proof}

\section[A square and a reciprocal unit]{A positive element as a square plus a reciprocal unit}
\label{sec:sieve128}

The denominator \(UV\) in the two-unit test contributes
four degrees after substitution in a monic quadratic.
We can remove one factor from this denominator by using a
square in place of the first unit. The arithmetic issue is
to arrange that an indefinite binary quadratic form has
all its prime divisors in the specified set.

\begin{lemma}\label{lem:sieve128}
Let \(S\) be any set of primes \(1\bmod4\) that omits only
\(o(X/\log X)\) primes in this progression up to \(X\).
Put \(R=\Z[S^{-1}]\). Let \(4\mid L\), \(L>0\), let \(u_0\)
be odd and let \(v_0\equiv1\bmod4\) be coprime to \(L\).
For \(d\in R\) with \(v_0(d-u_0^2)\equiv1\bmod LR\),
\[
 d>0\quad\Longleftrightarrow\quad
 d=w^2+1/V,\qquad w\in u_0+LR,\quad
 V\in R^\times\cap(v_0+LR).
\]
In the positive case infinitely many distinct \(w\) occur.
\end{lemma}

\begin{proof}
Every unit congruent to one modulo four is positive.
For the converse discard the prime powers in \(L\) supported
on \(S\), which leaves \(LR\) unchanged. Write \(d=A/c\)
with \(A,c>0\) integral and \(c\) supported on \(S\).
Then \(Ac\equiv2\bmod4\), so \(Ac\) is not a square.
Choose \(r\in[-L,-1]\) congruent to \(cu_0\bmod L\).
Consider
\[
 a=rb+Ln,\qquad Q(b,n)=Acb^2-a^2 .
\]
This is an irreducible integral binary quadratic form.
For \(p\mid L\), \(Ac-r^2\equiv c^2/v_0\bmod p\) is a
unit. Thus \(Q\) is primitive and for every prime \(p\)
\[
 \rho(p):=\#\{n\bmod p: Q(1,n)\equiv0\bmod p\}<p .
\]
Extend \(\rho\) multiplicatively to squarefree integers.
We seek primes \(b\in S\) and integers \(n\) such that
\(Q(b,n)>0\) has no prime divisor outside \(S\).

Choose a closed interval \(I\subset(0,1)\) of positive
length and a smooth function \(0\le W\le1\) of positive
integral supported in a compact subinterval of \((0,1)\)
so that \(Q\) is strictly positive on \(I\times\operatorname{supp}W\).
This is possible near \(n/b=-r/L\).
Use weights
\[
       \alpha_b={\bf1}_{b\in S,\ b/N\in I},\qquad
       \alpha_b W(n/N),\qquad
       X=N\left(\int W\right)\sum_b\alpha_b
                    \asymp N^2/\log N .
\]
Thus \(Q(b,n)\asymp N^2\) on our support. All constants
may depend on the fixed data. For squarefree \(l\), write
\[
 \sum_{l\mid Q(b,n)}\alpha_b W(n/N)
       =X\frac{\rho(l)}{l}+R_l .
\]
We use the estimate
\begin{equation}\label{eq:level128}
                \sum_{l\le N^{1.30}}|R_l|\ll N^{2-\xi}
                  \qquad(\xi>0)
\end{equation}
by adapting the lattice argument of Irving~\cite[Theorems~2.1 and 3.1]{Irving128} on dyadic
intervals. In this display and the ensuing sieve sums only
squarefree moduli are used. The input weight on \(b\) is
bounded by one and supported on primes, exactly as required.

We detail why this level estimate applies in degree two.
Irving's almost-prime application is stated for degrees at
least three. The distribution argument in his Section~3 uses
the bound on the number of projective roots modulo the
modulus and the divisor bound for nonzero values at short
vectors. Here, for a root \(t\bmod l\) with \(\rho(l)>0\)
the lattice \(n\equiv tb\bmod l\) has determinant \(l\),
and there are at most \(2^{\omega(l)}\) such roots.
Pairs with \((b,l)>1\) cost \(O_\epsilon(N^{1+\epsilon})\)
in the sum, since \(b\) is prime and then \(b\mid n\)
for \(N\) large. Indeed there are \(O(N)\) such pairs,
each counted at most \(O_\epsilon(N^\epsilon)\) times,
including multiplicities. On coprime pairs each occurrence
belongs to just one root. Every nonzero vector \(\mathbf z\)
of a root lattice satisfies \(l\mid Q(\mathbf z)\ne0\),
hence has length \(\gg\sqrt l\). In particular each shortest
vector for \(l\asymp H\) has length \(\asymp\sqrt H\),
and occurs for \(O_\epsilon(H^\epsilon)\) choices of lattice
by the divisor bound. Thus the hypotheses used in the
lattice argument hold. More explicitly, for \(H\ge N^{1/2}\)
the lattices with shortest vector having first coordinate
of absolute value below \(H^{1/2-\eta}\) number
\(O_\epsilon(H^{1-\eta+\epsilon})\) for fixed small \(\eta>0\).
Their point counts and main terms are individually
\(O(N^2/H)\) by the length bound. For the others group
the first coordinate dyadically, orienting it positively.
For each fixed first coordinate there are
\(O_\epsilon(H^{1/2+\epsilon})\) lattices, and their first
coordinate projections are all \(\Z\). Splitting into
sublists without repeated first coordinate and using
\cite[Theorem~2.1]{Irving128} as in the last step of his
Theorem~3.1 gives a total
\(O_\epsilon(N^{1+\epsilon}H^{3/4+\eta/2})\)
on the dyadic interval. Here one takes the small parameter
in that estimate sufficiently small in terms of \(\epsilon\). The condition \(H<M_1N^{1-\delta}\)
in the second range of that theorem holds for small \(\delta\)
since \(M_1\gg H^{1/2-\eta}\) and \(H\le N^{1.30}\).
The range \(H<N^{1/2}\) also follows by counting \(n\) in
each progression for each prime \(b\), with total error
\(O_\epsilon(N^{3/2+\epsilon})\).
These bounds give \eqref{eq:level128} with, for example,
\(\eta=1/100\) and sufficiently small \(\epsilon\).

\paragraph{The two sets of primes to be removed.}
Put \(\mathcal P=\{p:p\equiv3\bmod4\}\),
\(\mathcal E=\{p:p\equiv1\bmod4,\ p\notin S\}\), and write
\[
 g(p)=\rho(p)/p,\qquad
 V_{\mathcal T}(z)=\prod_{\substack{p<z\\p\in\mathcal T}}(1-g(p))
 \quad(\mathcal T=\mathcal P,\mathcal E).
\]
Use \(g\) multiplicatively on squarefree integers.
Outside a fixed finite set,
\(\rho(p)=1+\left(\frac{Ac}{p}\right)\).
The quadratic characters of \(Ac\) and \(-1\) are independent
since \(Ac>0\) is nonsquare. The prime number theorem for
fixed progressions and partial summation give
\[
 \sum_{\substack{p\le z\\p\in\mathcal P}}
       \frac{\rho(p)\log p}{p-\rho(p)}
           =\tfrac12\log z+O(1),\qquad
 V_{\mathcal P}(z)\asymp(\log z)^{-1/2}.
\]
In particular the hypotheses of Iwaniec's half-dimensional
sieve~\cite[Theorem~1]{Iwaniec128} hold. See also the formulation in \cite[Lemma~1]{IT128}. In the form we need,
for a nonnegative weighted sequence of mass parameter \(Y\)
with weighted counts \(Yg(l)+r_l\) on multiples of squarefree
\(l\) supported on \(\mathcal P\), the weight remaining
after excluding all primes of \(\mathcal P\) below \(z\)
lies between
\[
 c_1Y V_{\mathcal P}(z)-\sum_{l<z^{6/5}}|r_l|,
 \qquad
 c_2Y V_{\mathcal P}(z)+\sum_{l<z^{6/5}}|r_l|
\]
for large \(z\), with \(c_2>c_1>0\). The sums are over
the indicated squarefree moduli. The lower function is
positive since the ratio of logarithms is \(6/5>1\).
For real weights \(w_a\ge0\) take \(\lfloor t w_a\rfloor\)
copies of each \(a\), choosing distinct positive integers
congruent to it modulo the product of the sieving primes.
Every condition in the remainder sums is unchanged on
these copies. Use mass parameter \(tY+2\), divide by \(t\)
and let \(t\) tend to infinity with the finite sieve fixed.
Here one first sums errors only over divisors of the product,
then enlarges the sums after passing to the limit.

We record elementary auxiliary sieve weights to avoid any
assumption on the rate of convergence of the density of \(S\).
For primes \(p<y\) in a specified set with densities
\(0\le g_*(p)\le\min(3/p,\,1-\epsilon_0)\), \(\epsilon_0>0\),
there are upper and lower weights \(U_*,L_*\) for avoiding
their forbidden events. They are linear combinations of the
indicators of simultaneous events at primes dividing squarefree
\(l\le y^B\), with coefficients bounded by \(O(\log\log(3y))\).
In the independent model with probabilities \(g_*(p)\),
for any prescribed \(\gamma>0\) they satisfy
\[
 V_*\le\mathbb E U_*\le(1+\gamma)V_*,
 \qquad 0\le\mathbb E(U_*-L_*)\le\gamma V_*,
 \qquad V_*=\prod_p(1-g_*(p)),
\]
where \(B\) depends only on \(\epsilon_0,\gamma\).
Indeed partition the primes by
\(y^{2^{-i-1}}\le p<y^{2^{-i}}\), \(i\ge0\).
The sum of probabilities in each block is bounded by an
absolute constant \(C_0\) by Mertens' theorem, so its product
of survival probabilities is bounded below by a positive
constant depending on \(\epsilon_0\).
Take the even and odd inclusion-exclusion truncations \(U_i,L_i\)
at \(k_i=2(K+i)\) and \(k_i+1\) terms in the sense of the
number of distinct primes in a product. Their expected
difference is at most \(C_0^{k_i+1}/(k_i+1)!\).
Put
\[
 U_*=\prod_i U_i,\qquad
 L_*=U_*-\sum_i(U_i-L_i)\prod_{j\ne i}U_j .
\]
The inequalities follow by telescoping against the true
indicators and by taking \(K\) sufficiently large.
The modulus bound follows from
\(B=\sum_{i\ge0}(k_i+1)2^{-i}<\infty\).

\paragraph{Forcing a divisor before sieving.}
Put \(z=N^{1.01}\). To ensure that no single omitted
prime can account for almost all of \(Q\), count a pair
once for each prime
\[
 h\in S,\qquad N^{0.02}<h<N^{0.04},\qquad h\mid Q.
\]
The factor
\(H_N=\sum_{h\in S,\ N^{0.02}<h<N^{0.04}}g(h)\)
tends to \(\frac12\log 2>0\) by the same character computation
and the density assumption, using partial summation.
Each pair has bounded multiplicity because \(Q\ll N^2\).

For the small primes we impose a stronger restriction.
Write \(\mathcal B=\{p:p\equiv1\bmod4\}\), and use
\(V_{\mathcal B}\) with the same convention as above.
Use the auxiliary weights on the primes of \(\mathcal B\)
below \(y=N^\alpha\) with \(g_*=g\), choosing
\(0<\gamma<c_1/(2c_2)\), then \(0<\alpha<0.01\)
so small that \(\alpha B<0.04\).
Count the marked pairs with the two nonnegative weights
\(U_*\) and \(U_*-L_*\) separately, multiplying by
\(\alpha_b W(n/N)\) as before. For each weight \(T\)
the mass parameter for the half-dimensional sieve is
\(XH_N\mathbb E T\). Indeed, for the moduli \(l<z^{6/5}\)
supported on \(\mathcal P\) the main term on multiples of
\(l\) is \(XH_N\mathbb E T\,g(l)\), since \(y<N^{0.02}\) and the three sets
of primes are disjoint. The summed error in both cases is
\(O(N^{2-\xi/2})\) by \eqref{eq:level128}. The actual
moduli are at most
\(N^{0.04+0.04+1.01\cdot6/5}<N^{1.30}\), and each factors
uniquely into the three parts, with coefficients
\(O(\log\log N)\).

Apply the lower half-dimensional sieve to the first
weight and the upper one to the second, then subtract.
The result counts with weight \(L_*\), bounded above by
the desired indicator for \(\mathcal B\) below \(y\).
Removing the bounded marking multiplicity shows that
\[
 \gg \frac{N^2}{\log N} V_{\mathcal P}(z)V_{\mathcal B}(y)
\]
distinct pairs have a marked divisor and avoid \(\mathcal P\)
below \(z\) and \(\mathcal B\) below \(y\).
The products are bounded below by fixed negative powers
of \(\log N\) by Mertens' theorem. Since
\(Q\equiv1\bmod4\) and \(Q<z^2\), no prime in
\(\mathcal P\) can divide any of these values. The marked
divisor forces any remaining prime \(q\in\mathcal E\)
dividing \(Q\) into the interval
\[
                   y\le q\le N^{1.99}.
\]

\paragraph{Large omitted primes.}
For such a prime \(q\) and sufficiently large \(N\), \(q\mid Q\)
imposes at most two lines through the origin modulo \(q\),
unless \(q\mid b,n\) simultaneously. The latter pairs cost
\(O(N)\) in total since \(b\) is prime, \(b\asymp N\)
and \(n=O(N)\). Each line gives a lattice \(\Lambda\) of
determinant \(q\). Both vectors of a reduced basis have
length \(\asymp\sqrt q\), by the same shortest-vector
argument as above. Enlarge the region to \(0<b,n\le N\),
discarding the original weights. For every squarefree
\(l\) coprime to \(q\) each pair of residues modulo \(l\)
occurs in this lattice and contributes
\[
             \frac{N^2}{q l^2}
                +O\left(\frac{N}{l\sqrt q}+1\right)
\]
points. Indeed the reduction is onto by the determinant,
and each class is a translate of \(l\Lambda\). Counting
fundamental parallelograms meeting the boundary gives the
error.

Use an upper auxiliary weight on primes \(p<N^\beta\)
for fixed \(0<\beta<\alpha\) to be chosen. Exclude \(p\mid b\)
at every prime and also \(p\mid Q\) if
\(p\in\mathcal P\cup\mathcal B\). These conditions hold
on every pair still to be counted. The local forbidden
density is
\[
 g_*(p)=\frac1p+\left(1-\frac1p\right)
              g(p){\bf1}_{p\in\mathcal P\cup\mathcal B}.
\]
It satisfies the bounds for the auxiliary weights, with
\(\epsilon_0=2/9\). Take \(\gamma=1\) in that construction
and fix \(\beta\) with \(\beta B<0.001\).
The mass from the main terms is at most
\[
 \ll_\beta \frac{N^2}{q\log N}
                     V_{\mathcal P}(z)V_{\mathcal B}(y),
\]
by Mertens' theorem, since changing fixed positive exponents
of \(N\) in these products costs bounded factors. Using even
\(l^2\) residue pairs at each modulus, the total lattice
error for this \(q\) is
\[
 \ll (\log\log N)
  \left(N^{0.002}\frac{N}{\sqrt q}+N^{0.003}\right)
       \ll \frac{N^2}{q}N^{-0.002},
\]
because \(N/\sqrt q\ge N^{0.005}\). Finally
\(\sum_{q\in\mathcal E,\ N^\alpha\le q\le N^{1.99}}1/q=o(1)\)
by partial summation from the hypothesis on \(S\).
The losses are therefore of smaller order than the lower
bound for marked pairs.

For every remaining pair put
\[
             w=\frac{a}{cb},\qquad
             V=\frac{(cb)^2}{Q(b,n)} .
\]
Then \(V\in R^\times\), \(w\equiv u_0\bmod LR\) and
\(1/V=d-w^2\equiv1/v_0\bmod LR\), as required.
Discarding \(b\mid n\) costs only \(O(N)\) pairs. Otherwise
\(n/b\) is reduced, so the resulting values of \(w\)
are distinct. Moreover all prime divisors of \(Q\) exceed
or equal \(N^\alpha\) and their number is bounded in terms
of the fixed data. This proves the lemma.
\end{proof}

\subsection{A sextic with a polynomial input}
\label{sec:sextic128}

The change from a unit to a square reduces the degree.
It also permits odd degree extensions with several real
places. For the one remaining unit it suffices to have
positivity at some real place, since the other summand
is always nonnegative there.

Let \(L_\infty=\bigcup_{j\ge0}
\Q(\zeta_{3^{j+1}}+\zeta_{3^{j+1}}^{-1})\).
Use \(S_-,S_+\) as in Section~\ref{sec:lit128} and \(T\)
as in Theorem~\ref{th:sparse128}.

\begin{theorem}\label{th:six128}
There is a recursive \(T'\subseteq S_+\setminus S_-\)
containing \(T\) with \(\sum_{q\in T'}q^{-s}<\infty\)
for every \(s>0\). Let \(S_-\subseteq S\subseteq S_+\)
with either \(T'\subseteq S\) or \(S\) of relative prime
density \(1/2\). Let \(M_0\) be any number field of odd
degree with \(E_5(M_0)=E_5(\Q)\), or any union of a
nested sequence of such fields. This includes \(\Q\), the
cubic and quintic fields of Section~\ref{sec:cubic128},
and \(L_\infty\). For every ring
\[
        \Z[S^{-1}]\subseteq R\subseteq\mathcal O_{M_0}[S_+^{-1}]
\]
there is a simultaneous representation
\[
 e\in W_i\ \Longleftrightarrow\ 0\in A_6(I_i(e),R^3)
          \ \Longleftrightarrow\ 0\in A_6(I(i,e),R^3)
         \qquad(i\ge0,\ e\in\Z)
\]
using the input polynomials of Theorem~\ref{th:lit128}.
The integer polynomial \(A_6(m,X,u,v)\) has degree six
in the witnesses, four in \(m\) and ten in total.
At the indicated inputs the surface is smooth and
geometrically integral with three essential variables.
It has a real point and smooth integral points at every
finite rational prime, and no point over \(\mathcal O_{M_0}\).
In every affirmative case its \(\Z[S^{-1}]\)-points are
Zariski dense. The binary reduction of Theorem~\ref{th:bin128}
also holds over all the displayed rings.
\end{theorem}

\begin{proof}
To construct \(T'\) we use the additional information on
prime divisors at the end of Lemma~\ref{lem:sieve128}.
List all triples \(A,c,D\) of positive integers with
\(c\equiv1\bmod4,\ D\) odd, \((c,4D)=1\) and
\(A\equiv2c\bmod4D\), with infinite repetitions.
At stage \(i\ge1\) use \(L=4D,\ u_0=v_0=1\) and
\(S_+\setminus S_-\) for the prime search in that proof.
The construction of the pairs uses only these congruences
and the density of the search set. In particular it does
not need the primes of \(c\) in the search set.
Find one pair of positive integers \(b,n\) with \(b\nmid n\), \(b\) in the search set,
\(Q(b,n)>0\), and all prime factors of \(Q(b,n)\) in
the search set. Require the set \(H_i\) consisting of \(b\)
and those prime factors to satisfy
\[
  \min H_i>\max\left(\{2^i\}\cup\bigcup_{j<i} H_j\right),
                 \qquad \min H_i>(2^i\#H_i)^i .
\]
An exhaustive search ordered by \(\max(b,n)\), with ties
broken lexicographically, terminates. Indeed the sieve gives
pairs with arbitrarily large minimum prime and bounded
number of prime divisors for each fixed triple. Put
\(T'=T\cup\bigcup_i H_i\). The separated finite sets give
recursiveness, and for \(i\ge1/s\) the contribution of
\(H_i\) to the sum in the theorem is below \(2^{-i}\).
Whenever \(c\) is supported on \(S\) and \(T'\subseteq S\),
the formulas of the lemma give lifts over \(\Z[S^{-1}]\).
The reduced fractions \(n/b\) are distinct at the repetitions.
This proves the required lifting assertion also for these
sparse supports. The interpolation of densities in
Theorem~\ref{th:sparse128} applies equally to \(T'\).

Retain \(A',D,W,M\) from the degree-eight construction and put
\[
 j=2(A'+DX),\quad w=1+4Du,\quad V=1+4Dv,\qquad
 C_m=W(j)+M(mj-1)^2 .
\]
Define
\begin{equation}\label{eq:six128}
 A_6(m,X,u,v)=\frac{V^2}{4D}
                    f\big(j,C_m+w^2+1/V\big).
\end{equation}
After clearing \(V^2\), reduction modulo \(4D\) gives the
same residues as in~\eqref{eq:poly128f}, since \(w^2\equiv1\).
This proves integrality coefficient by coefficient. The
highest witness part is a nonzero constant times
\[
                v^2\big((Mm^2-K)X^2+4u^2\big)^2 ,
\]
with \(K\) the coefficient in \(W\). Here \(Mm^2-K\ne0\);
the three independent linear factors over \(\overline\Q\)
rule out any constant direction of invariance. Direct
expansion gives the remaining degrees.

At a root in the upper ring the cleared numerator forces
\(V\ne0\). The elliptic coordinates \(j,Z=C_m+w^2+1/V\)
are rational by the curve hypothesis. This uses
Lemma~389.2 of \cite{Comp128} only for the additional example of the tower.
As before the monic equation implies that \(Z\) is integral
away from \(S_+\). Consequently \(V\) is a unit of the
upper ring and is one modulo four. Work in a finite layer
containing the witnesses and the inverse unit. Its norm
to \(\Q\) is positive by the same residue calculation as
in Theorem~\ref{th:ext128}. An odd degree field has an odd
number of real embeddings. Thus at least one such embedding
has \(V>0\). The rational number \(Z-C_m=w^2+1/V\) is
positive, so the order congruences and the real interval
of Section~\ref{sec:lit128} recover the input. The pole of
\(j\) again excludes integral witnesses. For the converse
the same prime multiples on the arc give \(Z-C_m>0\)
congruent to two modulo \(4D\) in the lower ring. The
lemma or its sparse version gives infinitely many lifts
on every chosen fibre. The argument for the binary
reduction needs only the rationality of the elliptic points.

Over characteristic zero the surface is the open subset
\(Z-C_m-w^2\ne0\) of the product of \(f=0\) and the
\(w\)-line, with \(V=(Z-C_m-w^2)^{-1}\). This proves
smoothness, geometric integrality, real solubility and the
claimed density by the infinitely many fibres. The same
isomorphism holds at primes \(q\nmid4D\), where \(j=Z=0\)
and a residue \(w\) avoiding the at most two forbidden
roots suffice. At \(q\mid4D\), we have
\[
             (A_6)_v=(8D/V) A_6-(2Z+1).
\]
The derivative is a unit modulo \(q\) as before, and the
coefficient of \(v^2\) is zero modulo \(q\), since its
numerator has a factor \((4D)^2\). Thus there is a
simple root modulo \(q\), which lifts.
\end{proof}

\section[Three additional denominator primes]{Denominators of sextic witnesses}
\label{sec:fast129}

The elliptic construction uses the fixed set \(S_-\).
The proof of Theorem~\ref{th:six128} inverts further primes
to express a positive number as a square plus a reciprocal
unit. We bound their number for a single point. For a rational
tuple its common denominator means the least positive integer
clearing all entries.

\begin{theorem}\label{th:fast129}
One can make the choices in Theorem~\ref{th:six128}, enlarging
\(T'\) within \(S_+\setminus S_-\) while preserving all its
stated properties, so that the following holds.
For every affirmative input and each allowed \(S\), there is
a Zariski dense set of solutions in \(\Z[S^{-1}]^3\) such
that the part of the common denominator outside \(S_-\)
is squarefree with at most four prime factors. All these
additional primes may be required to exceed any prescribed
bound.
\end{theorem}

The set of up to four primes can vary with the solution.
No bound on the primes in \(S_-\) or their exponents is
asserted. The improvement comes from applying the large sieve
directly to roots of the binary quadratic form. This permits
us to remove every small prime divisor except one that we
prescribe in advance.

\subsection{Distribution of the quadratic form}

Keep \(A,c,L,r,Q,I,W,\alpha_b,X,N\) from the proof of
Lemma~\ref{lem:sieve128}. In particular
\[
 Q(b,n)=Acb^2-(rb+Ln)^2,\qquad Ac\equiv2\bmod4 .
\]
For squarefree \(l\) put
\[
 \rho(l)=\#\{t\bmod l:Q(1,t)\equiv0\bmod l\},\qquad
 R_l=\sum_{l\mid Q(b,n)}\alpha_b W(n/N)
           - \frac{\rho(l)}l N\left(\int W\right)\sum_b\alpha_b .
\]

\begin{lemma}\label{lem:level129}
For any fixed \(0<\sigma<1\) there is a \(\xi>0\) such that
\[
        \sum_{\substack{l\le N^{2-\sigma}\\l\ {\rm squarefree}}}
                          |R_l|\ll N^{2-\xi}.
\]
The estimate is uniform for all complex weights
\(|\alpha_b|\le1\) supported on primes \(b\) with \(b/N\in I\).
\end{lemma}

\begin{proof}
The quadratic root large sieve is due in this generality
to Balog, Blomer, Dartyge and Tenenbaum~\cite{BBDT129}.
For the corresponding use of Poisson summation see also
Xiao~\cite[Section~5]{Xiao129}. We give the details for our
squarefree moduli and compactly supported weight.

Consider \(H\le l<2H\), \(l\) squarefree. Any interval of
length \(1/H\) contains at most \(O_Q(1)\) of the fractions
\(t/l\) coming from roots above, counted with multiplicity.
For its centre \(\theta\) choose coprime \(a,b_0\) with
\(1\le b_0\le\sqrt H\) and
\(|\beta|=|b_0\theta-a|\le 2/\sqrt H\) by Dirichlet
approximation. For such a root put \(u=b_0t-al\).
Then
\[
 |u-\beta l|\le b_0,\qquad |u|\ll\sqrt H,\qquad
 Q(b_0,u)=kl,\qquad 0<|k|\ll_Q1 .
\]
The nonvanishing follows from the nonsquare \(Ac\).
Fix \(k\). Let \(g_0=(u,b_0)=(l,b_0)\).
Since \(g_0^2\mid kl\) and \(l\) is squarefree, \(g_0\mid k\).
Reducing \(ku=kb_0t-aQ(b_0,u)\) modulo \(b_0\) gives
\(k\equiv a L^2u\bmod b_0/g_0\).
This leaves \(O_Q(1)\) classes of \(u\) modulo \(b_0\),
as \((a,b_0)=1\). On substituting for \(l\) in the first
inequality we obtain
\[
               |u(1+\beta L^2u/k)|\ll_Q b_0 .
\]
Indeed \(|\beta|(b_0^2+b_0|u|)\ll b_0\).
If \(|u|\) exceeds twice the implied constant times \(b_0\),
then \(|\beta L^2u/k|\ge1/2\), whence
\(|u+k/(\beta L^2)|\ll_Q b_0\).
Thus the classes lie in at most two intervals of length
\(O_Q(b_0)\). Each \(u\) determines \(l,t\), proving the bound.

Write \(e(x)=\exp(2\pi\mathrm i x)\). For complex
coefficients \(c_m\) and integer \(M\ge1\) this gives
\begin{equation}\label{eq:ls129}
 \sum_{l,t}\left|\sum_{m=1}^M c_m e(mt/l)\right|^2
             \ll_Q (H+M)\sum_{m=1}^M|c_m|^2 ,
\end{equation}
where the pairs range over the block and roots just described.
Indeed average the square modulus of the trigonometric
polynomial on an interval of length \(1/H\) about each point
of the circle. Its value at the centre is at most this average
plus the integral of the absolute derivative of the square
modulus. The intervals have bounded overlap, so Parseval's
identity and Cauchy--Schwarz give~\eqref{eq:ls129}.

Replace the divisibility condition by the sum over roots
of \(n\equiv tb\bmod l\). For \((b,l)=1\) this is exact.
For \(b\mid l\) both counts require \(b\mid n\), since
\(b\nmid L\) for large \(N\). There are \(O(N)\) such pairs
\(b,n\), each counted \(O_\epsilon(N^\epsilon)\) times by
the divisor bound on \(Q\asymp N^2\) and
\(\rho(l)\le2^{\omega(l)}\).
This bounds the total error of replacement.

Use the Fourier transform
\(\widehat W(y)=\int W(x)e(-xy)\,dx\).
Poisson summation gives the main term from frequency zero.
The other terms for each \(l\) have the form
\[
 \frac{N}{l}\sum_{t\bmod l:\,Q(1,t)\equiv0\bmod l}
       \sum_{j\ne0}\widehat W(jN/l)\sum_b\alpha_b e(jbt/l).
\]
Take \(J=\lfloor H N^{-1+\epsilon}\rfloor\).
Frequencies \(|j|>J\) contribute \(O(N^{-10})\) in total
by rapid decay, with the implied constant depending on
\(\epsilon\). If \(J=0\) this handles the block.
For \(1\le j\le J\) put
\(G_j(v)=(H/v)\widehat W(jN/v)\), \(H\le v\le2H\).
We have \(|G_j(v)|+H|G'_j(v)|\ll_W1\) uniformly, since
\(\widehat W\) and its derivative decrease rapidly.
Use
\[
         G_j(l)=G_j(H)+\int_H^{2H}
                      {\bf1}_{v\le l}G'_j(v)\,dv .
\]
For either the initial values or the scaled derivatives at
a fixed \(v\), write \(\gamma_j=G_j(H)\) or
\(\gamma_j=H G'_j(v)\), respectively. Grouping by \(m=jb\)
gives coefficients
\[
      c_m=\sum_{jb=m}\gamma_j\alpha_b,\qquad
      |c_m|\ll_W\tau(m),\qquad m\le NJ\le H N^\epsilon ,
\]
where \(\tau\) counts positive divisors. The root pairs with
\(v\le l\) form a subset in~\eqref{eq:ls129}.
By Cauchy--Schwarz, the sum of the absolute values of these
exponential sums over the pairs is
\(O_{\epsilon,Q,W}(H^{3/2}N^{4\epsilon})\), using
\(\sum_{H\le l<2H}\rho(l)\ll_\epsilon H^{1+\epsilon}\)
and the divisor bound (applied with sufficiently small
exponent). The integral has length \(H\) and the scaled
derivatives contribute \(1/H\). Negative frequencies satisfy
the same bound by conjugation. Restoring the factor \(N/H\)
gives \(O(N^{1+4\epsilon}\sqrt H)\) for the block.
Taking \(\epsilon<\sigma/20\) and summing proves the lemma.
\end{proof}

\subsection{A marked prime and at most two more factors}

\begin{lemma}\label{lem:fast129}
Let \(A,c,L\) be positive integers with \(4\mid L\),
\((c,L)=1\), \(c\equiv1\bmod4\) and \(A\equiv2c\bmod L\).
Let \(\mathcal S\) be a subset of the primes one modulo
four omitting only \(o(X/\log X)\) of them up to \(X\).
Choose \(r\in[-L,-1]\), \(r\equiv c\bmod L\).
There exist primes \(b\in\mathcal S\) and integers \(n\)
with \(b\nmid n\) such that
\[
        Q(b,n)=Acb^2-(rb+Ln)^2>0
\]
is a squarefree product of at most three primes in
\(\mathcal S\), all different from \(b\). The prime \(b\)
and all prime divisors of \(Q\) may be required to exceed
any prescribed bound.
\end{lemma}

\begin{proof}
Take the region and nonnegative weights of
Lemma~\ref{lem:sieve128} with \(u_0=v_0=1\) and
the prime variable restricted to \(\mathcal S\).
We do not require the primes of \(c\) to belong to
\(\mathcal S\). In particular \(X\asymp N^2/\log N\)
and \(Q\asymp N^2\) on the support. Mark a prime
\[
      h\in\mathcal H_N=\mathcal S\cap(N^{1/24},N^{1/12}),
             \qquad h\mid Q .
\]
A pair with several such divisors is counted once for each.
The multiplicity is bounded independently of \(N\).
For each mark sift out all primes other than \(h\) below
\(z=N^{2/3}\) from \(Q\). Write \(g(l)=\rho(l)/l\) and
\(V(z)=\prod_{p<z}(1-g(p))\). As in the preceding section,
\(\rho(p)=1+\left(\frac{Ac}{p}\right)\) outside a fixed
finite set. Hence the prime number theorem in progressions
gives
\[
 \prod_{w\le p<z}(1-g(p))^{-1}
 =\frac{\log z}{\log w}\big(1+O(1/\log w)\big)
                         \qquad(2\le w\le z).
\]
In particular \(V(z)\asymp1/\log z\). Omitting \(h\) leaves
the estimate uniform and changes \(V(z)\) by a factor
\(1+o(1)\). Moreover
\(\sum_{h\in\mathcal H_N}g(h)\to(\log2)/2\), by independence
of the quadratic characters of \(Ac\) and \(-1\) and partial
summation using the density hypothesis.

Apply the linear sieve of Friedlander and
Iwaniec~\cite[Theorem~11.12]{FI129} with level
\(D_0=N^{11/6}\). In our ranges its lower and upper
functions, divided by \(2e^{\gamma_{\rm E}}\) with
\(\gamma_{\rm E}\) Euler's constant, are
\[
 f_1(s)=\frac{\log(s-1)}s\quad(2\le s\le4),
       \qquad F_1(s)=\frac1s\quad(1\le s\le3).
\]
The weights on nonnegative sequences need not be integral,
since the sieve inequalities hold pointwise. Primes with
\(g(p)=0\) may be included by continuity of the finite
weight sums. For each \(h\), the mass parameter is \(Xg(h)\).
At squarefree moduli \(l\) coprime to \(h\), the divisibility
count is \(Xg(h)g(l)+R_{hl}\).
Put
\[
    B_0=2e^{\gamma_{\rm E}}X V(z)
                  \sum_{h\in\mathcal H_N}g(h)
                     \asymp\frac{N^2}{(\log N)^2}.
\]
The lower sieve gives total sifted weight at least
\(B_0(f_1(11/4)+o(1))\).
For \(z\le p\le N\), apply the upper sieve at level \(D_0/p\)
to the marked sequence restricted by \(p\mid Q\), with
mass parameter \(Xg(h)g(p)\). The argument
\((11/6-t_p)/(2/3)\), \(t_p=\log p/\log N\), ranges between
\(5/4\) and \(7/4\). The total weight of the corresponding
sifted pairs, summed over primes \(p\equiv3\bmod4\) in
this interval and over all marks, is at most
\[
 B_0\left(\sum_{\substack{z\le p\le N\\p\equiv3\bmod4}}
          g(p) F_1\left(\frac{11/6-t_p}{2/3}\right)+o(1)\right).
\]
In both applications the remainders have moduli at most
\(N^{1/12}D_0=N^{23/12}\). Each occurs a bounded number
of times since the mark exceeds \(N^{1/24}\) and for a
fixed mark the prime \(p\ge z\) is uniquely distinguished
from all the smaller sieve primes. Lemma~\ref{lem:level129}
makes the summed errors \(o(B_0)\).

The latter main coefficient tends by partial summation to
\[
 \frac12\int_{2/3}^1
     \frac{2/3}{11/6-t}\,\frac{dt}{t}
      =\frac2{11}\log(21/10).
\]
The lower coefficient is \((4/11)\log(7/4)\), leaving
a difference \((2/11)\log(35/24)>0\).

We may remove \(b\mid n\) at cost \(O(N)\).
For any remaining square divisor \(p^2\mid Q\) we have
\(p\ge N^{1/24}\). Since \(p\nmid AcL\) for large \(N\)
and \(p\nmid b\), Hensel's lemma puts the pairs on at
most two root lattices modulo \(p^2\). Every nonzero vector
on either lattice has length \(\gg p\) because its
nonzero quadratic value is a multiple of \(p^2\).
Thus packing discs gives \(O(1+N^2/p^2)\) pairs per prime.
The sum for \(N^{1/24}\le p\ll N\) is \(o(B_0)\).

For a remaining pair, \(Q/h<N^2\) for large \(N\), so it
has at most two prime factors since each is at least
\(z=N^{2/3}\). We have \(Q/h\equiv1\bmod4\), since
\(Q\equiv1\bmod4\) for odd \(b\) and the mark is one
modulo four. A divisor three modulo four therefore forces
one such prime below \(N\), already charged in the upper
sieve. Only primes one modulo four remain.

If an omitted prime \(q\equiv1\bmod4\) divides \(Q/h\), then
\(N^{2/3}\le q\le N^{47/24}\) up to a fixed factor in the
upper bound. Ignore the mark and use the upper linear
sieve on \(q\mid Q\), with level \(N^{1/48}\) and cutoff
\(N^{1/96}\). All our pairs survive this sieve since even
the mark is larger. The mass parameter is \(Xg(q)\)
and the survival product is \(O(1/\log N)\).
All the remainders summed over \(q\) have moduli
\(\ll N^{95/48}\) and occur at most once. Thus their sum
is \(o(B_0)\) by Lemma~\ref{lem:level129}. The total main
term is also \(o(B_0)\) since the sum of \(1/q\) over
these omitted primes is \(o(1)\) by partial summation.
The bounded marking multiplicity preserves the estimate.
This leaves a positive count as claimed, and \(b\nmid Q\)
follows from \(b\nmid Ln\).
\end{proof}
\subsection{Application to the common denominator}

\begin{proof}[Proof of Theorem~\ref{th:fast129}]
In the affirmative construction of Theorem~\ref{th:six128}
the chosen elliptic points have coordinates
\(j,Z\in\Z[S_-^{-1}]\), and the same holds for \(X\)
by the congruences there. Write \(d=Z-C_m=A/c>0\) with
\(c\) supported on \(S_-\) and put \(L=4D\).
Then \(A\equiv 2c\bmod L\) and \(c\equiv1\bmod4\).
For \(S\) of relative density \(1/2\) use
\(\mathcal S=S\setminus S_-\) in Lemma~\ref{lem:fast129}.
Put \(a=rb+Ln\). With \(b,Q\) from the lemma set
\[
       w=\frac{a}{cb},\qquad V=\frac{(cb)^2}{Q}.
\]
As in Lemma~\ref{lem:sieve128}, \(w,V\) are one modulo
\(L\), and \(d=w^2+1/V\). Thus outside \(S_-\) the
denominators of \(u=(w-1)/L\) and \(v=(V-1)/L\) divide
\(b\) and \(Q\), respectively, since \(L\) is coprime to
\(cbQ\) and both congruences are exact. These two integers
are coprime and \(bQ\) is squarefree with at most four
prime factors. Since \(b\nmid n\), unbounded \(b\) gives
infinitely many \(w\) above each elliptic point. Density
follows as before.

For the sparse version repeat the enumeration of \(A,c,D\)
in Theorem~\ref{th:six128}. At each step search using the
lemma with \(\mathcal S=S_+\setminus S_-\), imposing
squarefreeness and at most four prime divisors on \(bQ\).
Require all these primes to exceed both \(2^{i^2}\)
and those chosen at previous steps, where \(i\) is the
current step. This terminates by the lemma. Adding the
resulting list to \(T'\) preserves recursiveness and
convergence of the series there, and gives the same lifts
for every support containing the enlarged list.
\end{proof}

\begin{example}
For a finite illustration take \(A=1106478\), \(c=1\),
\(L=4\), \(b=509\) and \(a=535157\). Then
\[
 A b^2-a^2=274412069=349\cdot709\cdot1109.
\]
The orders of \(P\) at \(349,509,709,1109\) are
\(30,130,170,290\), respectively, so all four primes lie
in \(S_+\setminus S_-\). Taking \(w=a/b\) and
\(V=b^2/(A b^2-a^2)\) gives \(w,V\equiv1\bmod4\)
and \(w^2+1/V=A\). Their common denominator is exactly
the product of the four primes. This illustrates the lift
and makes no claim of minimality.
\end{example}

\subsection{Two common primes for any finite list of inputs}
\label{sec:sync129}

The four primes in Theorem~\ref{th:fast129} need not all be
chosen separately. For a rational tuple \(P'\), let \(d_*(P')\)
denote the part of its common denominator outside \(S_-\).

\begin{theorem}\label{th:sync129}
Enlarge \(T'\) once more within \(S_+\setminus S_-\), preserving
the properties in Theorem~\ref{th:six128}. Take any allowed
\(S\) and any nonempty finite list of affirmative sextic inputs
of that theorem, with repetitions permitted. In the product of
their surfaces there is a Zariski dense set of tuples of
\(\Z[S^{-1}]\)-points \((P'_1,\ldots,P'_k)\) satisfying
\[
 d_*(P'_i)=bh\,r_i,\qquad
          (r_i,bh)=1,\qquad (r_i,r_j)=1\quad(i\ne j).
\]
Here \(b,h\) are distinct primes and each \(r_i\) is a product
of one or two distinct primes. All primes in this display
may be required to exceed any prescribed bound.
\end{theorem}

In particular for \(k\ge2\), the pairwise greatest common
divisors outside \(S_-\) are exactly the same product of two
primes. The pair may change when the tuple is changed.

\begin{lemma}\label{lem:sync129}
Fix any finite nonempty list of data \(A_i,c_i,L_i\) as in
Lemma~\ref{lem:fast129}, and use its hypothesis on \(\mathcal S\).
Denote the corresponding forms by \(Q_i\). There are a closed
interval \(I\subset(0,1)\) of positive length and a positive
integer \(M_*\) divisible by four with the following property.
For \(N\) large, take
\[
 \begin{aligned}
  \mathcal B_N&=\{b\in\mathcal S:b/N\in I\},\\
  \mathcal H_N&=\{h\in\mathcal S:N^{1/96}<h<N^{1/48},
                                      \ h\equiv1\bmod M_*\}.
 \end{aligned}
\]
Give each pair \((b,h)\in\mathcal B_N\times\mathcal H_N\)
weight \(1/h\). Outside a set of relative weight \(o(1)\),
for each \(i\) there are sets \(\mathcal N_i\subset[1,N]\cap\Z\)
of at least \(\lfloor N^{3/5}\rfloor\) elements such that
\(b\nmid n\) and
\[
      Q_i(b,n)=h R_{i,n}>0 \qquad(n\in\mathcal N_i).
\]
Each \(R_{i,n}\) is coprime to \(bh\) and is a squarefree
product of one or two primes of \(\mathcal S\) at least
\(N^{2/3}\). The integers \(R_{i,n}\) are pairwise coprime
over all distinct pairs \((i,n)\).
\end{lemma}

\begin{proof}
Use \(M_*=8\prod_i A_i c_i\). By quadratic reciprocity,
\(Q_i(1,t)\) has exactly two roots modulo every sufficiently
large \(h\in\mathcal H_N\), for every \(i\). We may use
one small interval \(I\) about \(1/2\) in all the counting
regions of Lemma~\ref{lem:sieve128}. Indeed for each form
take \(n/N\) near the value making \(rb+L_i n=0\)
at \(b/N=1/2\), with \(r\) the corresponding representative
in \([-L_i,-1]\). Shrink the intervals to make every form
strictly positive on its scaled box, using separate functions
\(0\le W_i^*\le1\) of positive integral for \(n/N\).
In particular \(Q_i(b,n)\asymp N^2\) there. By partial summation,
\[
 \sum_{h\in\mathcal H_N}\frac1h\ \longrightarrow\
     \frac{\log 2}{\varphi(M_*)},\qquad
 \sum_{b\in\mathcal B_N,\ h\in\mathcal H_N}\frac1h
                      \asymp \frac{N}{\log N}.
\]

Fix \(i\). Let \(C_i(b,h)\) count all \(n\) in its box
satisfying the individual conditions, before requiring
coprimality between distinct cofactors. We claim that for
some \(c_i^*>0\) and \emph{every} subset \(\mathcal D\)
of the indicated product of primes,
\begin{equation}\label{eq:sync129}
 \sum_{(b,h)\in\mathcal D} C_i(b,h)
 \ \ge\ c_i^*\frac{N}{\log N}
             \sum_{(b,h)\in\mathcal D}\frac1h
        -o\left(\frac{N^2}{(\log N)^2}\right)
\end{equation}
uniformly in \(\mathcal D\). The subset can in particular
be chosen after computing the counts.

Use the proof of Lemma~\ref{lem:fast129} at each mark \(h\)
with the separate weights
\(\alpha_{b,h}={\bf1}_{(b,h)\in\mathcal D}\).
Keep \(z=N^{2/3}\) and \(D_0=N^{11/6}\).
For a fixed mark all distribution remainders use the same
weights and moduli at most \(hD_0\le N^{89/48}\).
The block estimate in the proof of Lemma~\ref{lem:level129},
including the correction when \(b\) divides the modulus,
bounds the sum of their absolute values by
\[
      O_\epsilon\big(N^{1+89/96+\epsilon}\big)
\]
for every \(\epsilon>0\), independently of the weights.
Here we take a smaller parameter in the block estimate
and absorb the number of dyadic intervals. As there are at
most \(N^{1/48}\) marks, the sum over all marks is
\(O_\epsilon(N^{187/96+\epsilon})\), which is negligible
for small \(\epsilon\). In particular we do not apply a
single distribution estimate with a weight depending on
the modulus.

In the main terms \(g(h)=2/h\) for every mark. Thus in
the calculation of the lower and upper linear sieve bounds
the factor \(B_0\) there is replaced by
\[
  2e^{\gamma_{\rm E}}V(z)\,
            N\left(\int W_i^*\right)
            \sum_{(b,h)\in\mathcal D}2/h ,
\]
where \(V(z)\asymp1/\log N\) is formed for \(Q_i\).
The normalised difference is still
\((2/11)\log(35/24)+o(1)>0\). The sieve errors multiplying
the main terms are uniform since the local densities are
unchanged apart from removal of the one prime \(h\).

All discarded pairs can be bounded in the full box,
independently of \(\mathcal D\). Marking multiplicities are
bounded because \(h>N^{1/96}\). Removing \(b\mid n\) and
square divisors costs \(O(N+N^{2-1/96})\) by the same
packing argument as before. For the omitted primes one
modulo four the new range is
\(N^{2/3}\le q\ll N^{2-1/96}\). Ignore the marks and apply
the upper linear sieve on \(q\mid Q_i\) in the full
weighted box with level \(N^{1/192}\) and cutoff \(N^{1/384}\).
These weights are independent of \(q\) and \(h\).
The total modulus is \(\ll N^{2-1/192}\) and each remainder
occurs at most once. Lemma~\ref{lem:level129} gives a power
saving, and the main term is \(o(N^2/(\log N)^2)\) by the
same reciprocal sum estimate. These estimates bound the
discarded \emph{weighted} counts. The surviving weight is
at most the number of surviving integers. This proves
\eqref{eq:sync129}.

Apply~\eqref{eq:sync129} to the set of pairs for which
\(C_i(b,h)<c_i^*N/(2h\log N)\). Their total weight is
\(o(N/\log N)\). Taking the union over the fixed list
still gives relative weight \(o(1)\).
For any remaining pair there are
\(\gg N^{47/48}/\log N\) choices in every box.
Choose the desired integers one at a time. Each previously
chosen cofactor contains at most two primes, each at least
\(N^{2/3}\). For such a prime \(p\) and each \(i\), the
condition \(p\mid Q_i(b,n)\) excludes at most
\(2(N/p+1)\) integers \(n\) in the box because the leading
coefficient in \(n\) is \(-L_i^2\), a unit modulo \(p\)
for large \(N\). The loss during all
\(O(N^{3/5})\) selections is \(O(N^{3/5+1/3})\)
per box, smaller than the available count because
\(3/5+1/3<47/48\). The cofactors exceed one by their
size. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sync129}]
For each input choose any one elliptic point in the infinite
set used for the forward direction of Theorem~\ref{th:six128}.
It supplies the corresponding \(A_i,c_i,L_i\) as in the
proof of Theorem~\ref{th:fast129}, with \(c_i\) supported on
\(S_-\). If \(S\) has relative density one half, use
Lemma~\ref{lem:sync129} with \(\mathcal S=S\setminus S_-\).
We can thus obtain arbitrarily many choices above every one
of these elliptic points with the same \(b,h\) and with all
the remaining cofactors coprime in pairs. For large \(N\), all
the primes used are outside the finitely many divisors of
the \(L_i\).

To obtain the same assertion on sparse supports, enumerate all
nonempty finite lists of triples \(A_i,c_i,L_i\) satisfying
the hypotheses of Lemma~\ref{lem:fast129}, with repetitions
of every list infinitely often. At stage \(s\) take a list of
length at most \(s\). Search for \(b,h\) and \(s\) distinct
choices of \(n\) for each entry with the factorisation and
coprimality conclusions of Lemma~\ref{lem:sync129}, using
\(\mathcal S=S_+\setminus S_-\). Require all the primes
\(b,h\) and those of the cofactors to be outside the
divisors of the \(L_i\), above \(2^{s^2}\), and above all
primes chosen at earlier stages of this search. The search
over finite tuples of positive integers by increasing maximum
and then lexicographically is effective. It terminates by
the lemma. Adjoin all these primes to \(T'\). The new list
is recursive by the increasing thresholds, and at most
\(2+2s^2\) primes are added at stage \(s\), preserving the
convergence assertion of Theorem~\ref{th:six128}.
Every ring specified by the sparse alternative now admits
the required simultaneous lifts.

Indeed, for any of the choices for entry \(i\), put
\(a=rb+L_i n\). The formulas
\[
   w=\frac a{c_i b},\qquad V=\frac{(c_i b)^2}{hR_{i,n}},
   \qquad u=\frac{w-1}{L_i},\qquad v=\frac{V-1}{L_i}
\]
give a solution as before. The prime \(b\) divides the
denominator of \(u\) exactly once because \(b\nmid L_i n\).
Outside \(S_-\) the denominator of \(v\) is precisely
\(hR_{i,n}\), as this integer is prime to \(c_i b L_i\).
The congruences remove the factors of \(L_i\) exactly as
in Theorem~\ref{th:fast129}. The coordinate \(X\) adds
no denominator outside \(S_-\).

It remains to check density in the product. Over any fixed
tuple of the chosen elliptic points the fibres are open
subsets of affine lines in the parameters \(w\). The
allowed tuples contain Cartesian grids with arbitrarily
many distinct values along every axis, because the
coprimality requirement holds for the whole collection of
choices simultaneously. A polynomial vanishing on every
one of these grids is zero by successive univariate
interpolation on one grid larger than its degree. This also
applies to regular functions on the open product after
clearing the nonzero denominators. Hence the closure contains
the entire fibre over each chosen tuple. The chosen points
in every elliptic factor form an infinite set and thus a
dense subset of the curve. Their Cartesian product is dense
by taking the factors successively. Using the open product
description in the proof of Theorem~\ref{th:six128} now gives
density in the product of surfaces.
\end{proof}

\subsection{Three additional primes for a single point}
\label{sec:threeprime129}

For one point we can dispense with the marked prime.
The difficulty is a value of \(Q\) which is itself a large
prime omitted from \(\mathcal S\). A zero-density set of
primes could contain all the prime values found in one
box. We use a logarithmic number of boxes at the same
scale of \(Q\) and bound the second moment of the number
of representations of each prime.

\begin{theorem}\label{th:threeprime129}
The conclusion of Theorem~\ref{th:fast129} holds with
three in place of four, after a further enlargement of
\(T'\) preserving the properties in Theorem~\ref{th:six128}.
All three additional primes, when present, occur to the
first power and can be required to exceed any given bound.
\end{theorem}

We prove that \(Q(b,n)\) in Lemma~\ref{lem:fast129} can
be required to have at most two prime factors. In this
subsection write \(D=Ac\) locally, independently of the earlier modulus \(L/4\), so \(D>0\) and \(D\equiv2\bmod4\).
All implied constants may depend on the fixed form.

\paragraph{A second moment for prime values.}
For \(Y\) large and \(Y/10<q<Y\) prime, let \(R(q)\) be
the number of pairs of positive integers \(a,b\) with
\[
       D b^2-a^2=q,\qquad
       Y^{1/2}<b\le 2Y^{51/100},\qquad b\ \text{prime}.
\]
We claim that
\begin{equation}\label{eq:moment129p}
          \sum_{\substack{Y/10<q<Y\\q\ {\rm prime}}}R(q)^2
                                      \ll Y/\log Y .
\end{equation}

Let \(\varepsilon_D>1\) generate the positive norm-one units in
\(\Z[\sqrt D]\), using the classical Pell theorem and
discreteness. Write
\(\varepsilon_D^j=A_j+B_j\sqrt D\) for \(j\in\Z\).
For large \(Y\) each pair gives a root \(a/b\bmod q\)
of \(t^2=D\bmod q\). Two pairs with the same root give
elements \(a+b\sqrt D\) whose quotient lies in
\(\Z[\sqrt D]\). Indeed, after multiplication by the
conjugate of the denominator, both coefficients in the
numerator are divisible by \(q\). The quotient is a
positive unit of norm one. Consequently each of at most
two roots determines a single representative
\[
 x+y\sqrt D\in[\sqrt q,\varepsilon_D\sqrt q),\qquad
       D y^2-x^2=q,\qquad |x|,|y|\ll\sqrt Y
\]
whenever there is a pair. The representative is unique since two positive
representatives differ by a power of \(\varepsilon_D\).
The bounds follow by conjugation.
Every original pair above it is obtained by multiplication
by \(\varepsilon_D^j\) with \(|j|\le J\) for some \(J\ll\log Y\)
independent of \(q\). Its second entry is
\(\ell_j(x,y)=B_jx+A_jy\).

For a pair of indices \(j,k\) in this range, set
\(F_{j,k}=(Dy^2-x^2)\ell_j\ell_k\) and
\(\delta={\bf1}_{j\ne k}\).
Let \(N_{j,k}(Y)\) count integer pairs in the indicated box
where the three factors are primes larger than \(Y^{1/3}\).
For primes \(p\ge7\), \(p\nmid 2D\), the fraction \(g(p)\)
of residue pairs with \(p\mid F_{j,k}\) is
\[
 g(p)=\frac{r_p(p-1)+1}{p^2},\qquad
 r_p=2+\delta+\left(\frac{D}{p}\right)
                   -\delta {\bf1}_{p\mid B_{j-k}} .
\]
Indeed the quadratic has two lines of zeros or only the
origin. Neither line is a zero line of \(\ell_j\) or
\(\ell_k\), since multiplication by a norm-one unit
preserves the form and is invertible modulo \(p\).
The determinant of the linear forms is \(B_{j-k}\).
Thus \(r_p\) counts the distinct lines. In particular
\(1/p\le g(p)\le4/p\). Extend \(g\) multiplicatively on
squarefree products of these primes.

We include the upper sieve estimate to make its uniformity
in \(j,k\) explicit. Set \(R=Y^{1/100}\),
\(h(p)=g(p)/(1-g(p))\), and write \(h\) for its
multiplicative extension. All the following sums use
squarefree products of the allowed primes, including one.
Let \(G=\sum_{d<R}h(d)\). Choose coefficients by
\[
 g(d)\lambda_d=G^{-1}
       \sum_{m<R,\ d\mid m}\mu(m/d)\mu(m)h(m).
\]
Then \(\lambda_1=1,\ |\lambda_d|\le 1/g(d)\le d\).
The square of \(\sum_{d<R,\ d\mid F_{j,k}}\lambda_d\)
majorises the desired indicator. On a box of side
\(O(\sqrt Y)\) the count for divisibility by \(l\)
is \(g(l)\) times the number of lattice points in the box,
up to \(O(\sqrt Y\,l+l^2)\), by summing over residue pairs.
The total error after expansion of the square is
\(O(\sqrt Y R^6+R^8)\). The coefficient of the main term is
\[
 \sum_{d,e<R}\lambda_d\lambda_e g([d,e])
 =\sum_{m<R}\frac{1}{h(m)}
       \left(\sum_{m\mid d,\ d<R}g(d)\lambda_d\right)^2
 =1/G .
\]
Here \([d,e]\) denotes the least common multiple.
The first equality uses \(1/g(l)=\sum_{m\mid l}1/h(m)\)
and the second follows by inversion.

For sufficiently small fixed \(\eta>0\),
\[
 G\gg\prod_{p<R^\eta}(1-g(p))^{-1}.
\]
In fact, on the divisors of \(\prod_{p<R^\eta}p\) with
weights proportional to \(h(d)\), the mean of \(\log d\)
is \(\sum_{p<R^\eta}g(p)\log p\le4\eta\log R+O(1)\).
Less than half the weight is lost by imposing \(d<R\).
Using the prime number theorem in fixed progressions for
the nonprincipal quadratic character of \(D\), we obtain
the uniform upper bound
\begin{equation}\label{eq:pair129p}
 N_{j,k}(Y)\ll \frac{Y}{(\log Y)^{2+\delta}}
   \begin{cases}
     1 & (j=k),\\
     \displaystyle\prod_{p\mid B_{|j-k|},\ p\nmid2D,\ p\ge7}
                              (1+C/p) & (j\ne k),
   \end{cases}
\end{equation}
with a fixed \(C>0\). Indeed the factors where distinct
lines coalesce increase the generic survival product by
at most \(1+C/p\) each.

The product on the second line of~\eqref{eq:pair129p}
has bounded mean over \(1\le m=|j-k|\le 2J\).
To see this, for each allowed prime let \(o_p\) be the
least positive index with \(p\mid B_{o_p}\).
Such indices are the positive multiples of \(o_p\) since
they are the powers of \(\varepsilon_D\) which are scalar modulo
\(p\) in the quadratic algebra. For a squarefree \(d>1\)
let \(o_d\) be the least common multiple of these indices
over the prime factors. Expanding and averaging the product
therefore gives an upper bound
\[
 1+\sum_{d>1}\frac{C^{\omega(d)}}{d o_d}
 \le 1+\sum_p\frac{C}{p o_p}\prod_{\ell<p}(1+C/\ell)
 \ll 1+\sum_p\frac{(\log p)^C}{p o_p},
\]
where we grouped by the largest prime. For
\(p\in[H,2H]\) with \(o_p\ge H^{1/3}\) the contribution
is \(O(H^{-1/3}(\log(2H))^C)\). The other primes divide
\(\prod_{1\le m\le H^{1/3}}B_m\), whose logarithm is
\(O(H^{2/3})\), so their contribution obeys the same bound.
Summation over dyadic \(H\) proves convergence.

For each \(q\), the square of the total for its at most
two roots is bounded by twice the sum of the two squares.
Expand the latter using the indices \(j,k\) above each
representative, then enlarge to the whole box in \(x,y\).
The value \(Dy^2-x^2\) determines \(q\), so summing
over the box already sums over \(q\). The diagonal of
\eqref{eq:pair129p} contributes \(O(JY/(\log Y)^2)\),
and the other pairs \(O(J^2Y/(\log Y)^3)\) by the mean bound.
This proves~\eqref{eq:moment129p}.

\paragraph{A family of boxes.}
For \(N=2^i\sqrt Y\) with integral \(i\ge0\) and
\(N\le Y^{51/100}\), put \(M=Y/N\) and
\(\theta=(\sqrt D-r)/L\). Give \(b\) the weight
\(\alpha_b={\bf1}_{b\in\mathcal S,\ N<b\le3N/2}\).
Choose a nonzero smooth function \(0\le W\le1\) supported
in \((-1/(5\sqrt D L),-1/(10\sqrt D L))\).
Give \(n\) the weight \(W((n-\theta b)/M)\).
On this support put \(a=rb+Ln=\sqrt D b-u\). Then
\[
     M/(10\sqrt D)<u<M/(5\sqrt D),\qquad
                Q=u(2\sqrt D b-u).
\]
Since \(M\le N\), it follows that
\[
   a>0,\qquad Y/10<Q<3Y/5,\qquad b^2>Y .
\]
In particular \(b\nmid n\), as otherwise \(b^2\mid Q\).
The intervals of \(b\) are disjoint, and their number
is \(\asymp\log Y\).

For squarefree \(l\) write
\[
 X=M\left(\int W\right)\sum_b\alpha_b,\qquad
 R_l=\sum_{l\mid Q(b,n)}\alpha_b W((n-\theta b)/M)
                       -X\rho(l)/l ,
\]
where \(\rho(l)\) is the root count of
Lemma~\ref{lem:level129}. The density assumption gives
\(X\asymp Y/\log Y\) uniformly. In every box
\begin{equation}\label{eq:boxes129p}
                  \sum_{\substack{l\le Y^{11/12}\\ l\ {\rm squarefree}}}
                                    |R_l|\ll Y^{1-\xi}
\end{equation}
for some fixed \(\xi>0\).

Here are the changes to the proof of Lemma~\ref{lem:level129}.
The congruence \(n\equiv tb\bmod l\), summed over roots \(t\),
counts divisibility exactly. If \(b\mid l\), both counts
vanish on this support since \(b\nmid nL\). The remaining
Poisson frequencies have the form
\[
 \frac{M}{l}\sum_t\sum_{j\ne0}\widehat W(jM/l)
                  \sum_b\alpha_b e(jb(t-\theta)/l).
\]
For \(H\le l<2H\) the shift \(-\theta/l\) is \(O(1/H)\),
so the same bounded overlap and large sieve estimate
\eqref{eq:ls129} hold for the shifted fractions.
Take \(|j|\le H Y^\epsilon/M\), with the tail negligible
by rapid decay as before. For \(j>0\) the functions
\((H/v)\widehat W(jM/v)\) on \(H\le v\le2H\) have bounded
size and derivative \(O(1/H)\). Use the same integration
in \(v\) as before. At each fixed \(v\) the coefficients
after grouping by \(m=jb\) are \(O(\tau(m))\) and supported
up to \(K=2NHY^\epsilon/M\). If frequencies remain,
\(K\ge H\). By~\eqref{eq:ls129} and Cauchy--Schwarz the
block costs at most
\[
 \ll_\epsilon \frac{M}{H}H^{1/2}K Y^{2\epsilon}
         \ll_\epsilon N\sqrt H\,Y^{3\epsilon}
\]
including negative frequencies, by the divisor bound and
\(\sum_{H\le l<2H}\rho(l)\ll_\epsilon HY^\epsilon\).
Since \(51/100+11/24<1\), a sufficiently small
\(\epsilon>0\) gives~\eqref{eq:boxes129p}.

\paragraph{Sifting without a mark.}
Use the proof of Lemma~\ref{lem:fast129} with
\(z=Y^{1/3}\), level \(Y^{11/12}\) and no mark.
For clarity, put \(g(l)=\rho(l)/l\) and
\(V(z)=\prod_{p<z}(1-g(p))\) as in that proof.
The linear lower sieve has parameter \(11/4\) and gives
sifted weight at least
\[
     2e^{\gamma_{\rm E}}XV(z)
          \big((4/11)\log(7/4)+o(1)\big).
\]
For primes \(z\le p\le\sqrt Y,\ p\equiv3\bmod4\),
use the upper sieve for \(p\mid Q\) at level
\(Y^{11/12}/p\). The summed main coefficient, with the
same normalisation, is at most
\[
   \frac12\int_{1/3}^{1/2}
           \frac{1/3}{11/12-t}\,\frac{dt}{t}+o(1)
       =\frac{2}{11}\log(21/10)+o(1).
\]
This is precisely the earlier integral after changing
scale. The errors are uniform by~\eqref{eq:boxes129p},
since \(p\) is distinguished from all sieve primes.
The difference of the two constants is positive.

Square factors \(p^2\mid Q\) with \(p\ge Y^{1/3}\)
cost \(O(\sqrt Y+N^2Y^{-1/3})\) pairs by the same root
lattice packing argument in a box of side \(O(N)\).
This is \(o(Y/(\log Y)^2)\) uniformly. The remaining
values are squarefree and have at most two prime factors
as \(Q<Y=z^3\). Since \(Q\equiv1\bmod4\), any prime
factor three modulo four would force one at most \(\sqrt Y\),
already removed. If \(Q\) has two factors and a prime
\(q\) outside \(\mathcal S\) divides it, then
\(Y^{1/3}\le q\le Y^{2/3}\). Apply the upper sieve to
\(q\mid Q\) at level \(Y^{1/6}\) with cutoff \(Y^{1/12}\).
The remainders have moduli at most \(Y^{5/6}\), with
\(q\) distinguished, so~\eqref{eq:boxes129p} applies.
The main terms total
\[
 \ll\frac{X}{\log Y}
     \sum_{\substack{Y^{1/3}\le q\le Y^{2/3}\\
                 q\equiv1\bmod4,\ q\notin\mathcal S}}\frac1q
                =o(Y/(\log Y)^2)
\]
by partial summation, with the sum over primes.

Each box thus gives \(\gg Y/(\log Y)^2\) pairs before
removing the case of a single omitted prime. Summing over
the boxes gives \(\gg Y/\log Y\) distinct pairs since
the weights are at most one and the intervals are disjoint.
The total loss when \(Q=q\) is a single omitted prime is
at most
\[
 \sum_{\substack{Y/10<q<Y,\ q\ {\rm prime}\\
             q\equiv1\bmod4,\ q\notin\mathcal S}} R(q)
 \le \big(o(Y/\log Y)\big)^{1/2}
                  \left(\sum_q R(q)^2\right)^{1/2}
 =o(Y/\log Y)
\]
by~\eqref{eq:moment129p}. Thus the stronger version of
Lemma~\ref{lem:fast129} holds. All primes exceed any
prescribed bound once \(Y\) is sufficiently large.

\begin{proof}[Proof of Theorem~\ref{th:threeprime129}]
In the application of Lemma~\ref{lem:fast129} use the
just-proved two-factor conclusion. Then \(bQ\) is squarefree
with at most three prime divisors. The same congruences,
denominator divisibilities and density argument apply.
For the sparse version enumerate the triples with infinite
repetitions as in Theorem~\ref{th:fast129}, searching this
time for \(bQ\) with at most three prime divisors.
Keep the same lower bounds on the new primes. Adjoining
this new list to the previously constructed \(T'\)
preserves recursiveness and convergence of all the series.
\end{proof}

\subsection{One common prime for any finite list of inputs}
\label{sec:threesync129}

\begin{corollary}\label{cor:threesync129}
After a further enlargement of \(T'\) as in
Theorem~\ref{th:sync129}, there is also a dense set
of tuples as in that theorem with
\[
         d_*(P'_i)=b\,r_i,\qquad
             (b,r_i)=1,\quad(r_i,r_j)=1\quad(i\ne j),
\]
where \(b\) is prime and each \(r_i\) is a squarefree product
of one or two primes. All the primes may be required to
exceed any prescribed bound.
\end{corollary}

\begin{proof}
Take the finite list in Lemma~\ref{lem:sync129}, and use
the boxes of Section~\ref{sec:threeprime129}. Their intervals
of \(b\) are the same for all entries. The translated
weights in \(n\) are chosen separately for each form.
Write \(\mathcal B(Y)\) for the union of the sets of
allowed \(b\) and let \(M_b=Y/N\) in the unique box of
\(b\). Then \(\sum_{b\in\mathcal B(Y)}M_b\asymp Y\).
Let \(C_i(b)\) count the integers \(n\) in the support for
entry \(i\) which give a squarefree \(Q_i(b,n)\) with one
or two prime factors in \(\mathcal S\), all at least \(Y^{1/3}\).

For any \(\mathcal D\subseteq\mathcal B(Y)\) the preceding
sieve gives, with \(c_i^*>0\) independent of \(\mathcal D\),
\[
 \sum_{b\in\mathcal D} C_i(b)\ \ge\
     \frac{c_i^*}{\log Y}\sum_{b\in\mathcal D}M_b
                              -o(Y/\log Y).
\]
Indeed, multiply each \(\alpha_b\) by
\({\bf1}_{b\in\mathcal D}\). The estimate~\eqref{eq:boxes129p}
uses only the bound one on the coefficients, and the main
parameter is now the integral of the weight times \(M_b\)
times the number of retained primes in the box.
The main terms and bounds for their sieve errors are
proportional to this parameter, also when it is zero.
The losses from squares and omitted primes are bounded
in the original full boxes, with~\eqref{eq:moment129p}
used across all boxes together. This proves uniformity.

Apply this estimate to the subset where
\(C_i(b)<c_i^*M_b/(2\log Y)\). Its total \(M_b\)-weight
is \(o(Y)\). Outside the union of these exceptional sets
each entry has \(\gg Y^{49/100}/\log Y\) choices.
Select \(\lfloor Y^{3/10}\rfloor\) integers in each entry
successively, never reusing a prime of a selected \(Q_i\).
Every prime \(p\) to be avoided is at least \(Y^{1/3}\)
and rules out at most \(O(1+\sqrt Y/p)\) choices, since
the interval in \(n\) has length \(O(\sqrt Y)\) and the
leading coefficient of the corresponding quadratic is a
unit modulo \(p\). The total loss per entry is
\(O(Y^{3/10+1/6})=o(Y^{49/100}/\log Y)\).
Also \(b\nmid Q_i\), since \(b\nmid L_i n\).

In the sparse construction of Theorem~\ref{th:sync129}
repeat its search without the prime \(h\), taking
\(R_{i,n}=Q_i(b,n)\). Arbitrarily large grids exist by
the estimates just proved, so the search terminates.
At most \(1+2s^2\) primes enter at stage \(s\) with the
same increasing lower thresholds. Finally the denominator
and interpolation arguments there apply with
\(V=(c_i b)^2/R_{i,n}\). This gives the conclusion.
\end{proof}

\begin{example}
For a finite illustration of the simultaneous lift use
\(c=1,\ L=4,\ r=-3,\ b=3037\). The following values have
\(a\equiv b\bmod 4\).
\[
\begin{array}{rrr}
\toprule
 A & a & Ab^2-a^2\\
\midrule
98845610&30194197&1549\cdot1669\\
28698042&16269377&1709\cdot1741\\
5235422&6948973&1789\cdot1801\\
\bottomrule
\end{array}
\]
The orders of \(P\) at the six primes on the right in row
order are \(370,410,410,30,150,78\), and its order at
\(3037\) is \(255\). All seven primes thus belong to
\(S_+\setminus S_-\). With \(w=a/b\) and \(V=b^2/(Ab^2-a^2)\)
the common denominators of the pairs
\(((w-1)/4,(V-1)/4)\) have pairwise greatest common
divisor \(3037\). The script \path{verification129/windows129.py}
checks the calculation. These are examples of the lift
for rational differences, without a claim that the displayed
values of \(A\) come from particular computations.
\end{example}

\subsection{Prime support on two intervals}
\label{sec:windows129}

For the three-prime construction it suffices to impose a
condition on two intervals at arbitrarily large scales.
Write \(\mathcal E(S)=\{p\equiv1\bmod4:p\notin S\}\),
where \(p\) denotes a rational prime.

\begin{theorem}\label{th:windows129}
Let \(S_-\subseteq S\subseteq S_+\). Suppose that for
some fixed \(0<\eta\le1/12\) there are arbitrarily large
scales \(Y\) along which
\begin{equation}\label{eq:windows129}
 \sum_{\substack{p\in\mathcal E(S)\\
          Y^{1/2-\eta}\le p\le Y^{1/2+\eta}}}\frac1p=o(1),
 \qquad
     \#\big(\mathcal E(S)\cap[Y/10,Y]\big)=o(Y/\log Y).
\end{equation}
Let \(M_0\) be an odd-degree number field with
\(E_5(M_0)=E_5(\Q)\), or a union of a nested sequence
of such fields. For every
\(\Z[S^{-1}]\subseteq R\subseteq\mathcal O_{M_0}[S_+^{-1}]\),
the same sextic and input polynomials as in
Theorem~\ref{th:six128} satisfy
\[
 e\in W_i\quad\Longleftrightarrow\quad
 0\in A_6(I_i(e),R^3)\quad\Longleftrightarrow\quad
 0\in A_6(I(i,e),R^3)
 \qquad(i\ge0,\ e\in\Z).
\]
At affirmative inputs the density and denominator assertions
of Theorem~\ref{th:threeprime129} and
Corollary~\ref{cor:threesync129} hold in \(\Z[S^{-1}]\).
There is no requirement on the inclusion of \(T'\).
\end{theorem}

\begin{proof}
Replacing \(S\) in~\eqref{eq:windows129} by
\(\mathcal S=S\setminus S_-\) preserves the estimates, by
the zero prime density of \(S_-\) and partial summation.
Use the proof of Section~\ref{sec:threeprime129} with
\[
   \beta=1/2-\eta,\qquad d=1-\eta/4,\qquad
   z=Y^\beta,\quad D_0=Y^d,\quad N\le Y^{1/2+\eta/16}.
\]
There are still \(\asymp_\eta\log Y\) boxes. If all primes
one modulo four are used for \(b\), their total \(M_b\)-weight
is \(\asymp_\eta Y\) by the prime number theorem in progressions.
For large \(Y\) every interval of \(b\) lies in the first
interval of~\eqref{eq:windows129}. The missing weight is
at most \(2Y\sum 1/b=o(Y)\) over the missing primes there.

The level estimate~\eqref{eq:boxes129p} holds up to \(D_0\)
since \(1/2+\eta/16+d/2=1-\eta/16<1\).
The square-factor error per box is
\(O(\sqrt Y+N^2 Y^{-\beta})=o(Y/(\log Y)^2)\).
Apply the same linear sieve. Its lower argument
\(d/\beta\) lies between two and four, and
\((d-t)/\beta\) lies between one and three for
\(\beta\le t\le1/2\). The difference between the normalised
lower coefficient and the upper coefficient for primes
three modulo four is
\[
 \frac{\beta}{d}\log\frac{d-\beta}{\beta}
 -\frac12\int_\beta^{1/2}\frac{\beta}{d-t}\frac{dt}{t}
 =\frac{\beta}{2d}
       \log\frac{2(d-\beta)(d-1/2)}{\beta}>0 .
\]
Indeed \((d-\beta)(d-1/2)-\beta/2
 =3\eta/4-3\eta^2/16>0\).

Each prime in a product of two surviving factors lies
between \(Y^\beta\) and \(Y^{1-\beta}\).
The upper sieve for missing primes at level \(Y^{1/6}\)
with cutoff \(Y^{1/12}\) stays within \(D_0\) since
\(1-\beta+1/6<d\). Its total main term is negligible by
the first condition in~\eqref{eq:windows129}. For a single
missing prime use the second condition and the same moment
estimate~\eqref{eq:moment129p}, which covers all these boxes.
These bounds hold uniformly after restricting the set of
\(b\)'s, with the main terms proportional to its retained
weight. Thus the proof of Corollary~\ref{cor:threesync129}
gives the same conclusion. For its greedy selection one
can use the original bound \(p\ge Y^{1/3}\) and now has
\(M_b\ge Y^{1/2-\eta/16}\).

More explicitly, for an affirmative input take the infinite
set of elliptic points used in the forward construction in
Theorem~\ref{th:six128}, before lifting to \(w,V\).
As in the proof of Theorem~\ref{th:fast129}, their coordinates
\(X,j,Z\) are already in \(\Z[S_-^{-1}]\). With \(L=4D\)
in the notation of the sextic construction, each supplies
\(Z-C_m=A/c>0\) with \(c\) supported on \(S_-\),
\(c\equiv1\bmod4,\ (c,L)=1,\ A\equiv2c\bmod L\).
The estimates just proved apply to every finite list of
these fixed data. They give the lifts
\(w=a/(cb),\ V=(cb)^2/Q\) in \(\Z[S^{-1}]\), with
the required congruences and denominators.
The same Cartesian grids on the fibres prove density.
Conversely a point over \(R\) gives a point in the upper
ring \(\mathcal O_{M_0}[S_+^{-1}]\). Apply
Theorem~\ref{th:six128} directly with support \(S_+\) and
this upper ring, which is permitted since \(S_+\) has
relative prime density \(1/2\). This proves the reverse
implication under exactly the stated field hypotheses.
\end{proof}

\begin{corollary}\label{cor:logwindows129}
For \(S_-\subseteq S\subseteq S_+\) the conclusion of
Theorem~\ref{th:windows129} holds if
\[
           \limsup_{X\to\infty}
          \frac{\sum_{p\le X,\ p\in S}1/p}{\log\log X}
                     =\frac12 .
\]
\end{corollary}
\begin{proof}
All primes of \(S_+\) are one modulo four. Thus on some
sequence of \(X\) tending to infinity,
\(\sum_{p\le X,\ p\in\mathcal E(S)}1/p=o(\log\log X)\).
Put \(U=\log X\) and fix \(\eta=1/24\).
Integrate the first sum in~\eqref{eq:windows129} at \(Y=e^t\)
and the second count multiplied by \(te^{-t}\) against
\(dt/t\) over \(\sqrt U\le t\le U\).
A missing prime \(p\le X\) contributes at most
\[
   \frac1p\log\frac{1/2+\eta}{1/2-\eta}
      +\int_{\log p}^{\log(10p)}e^{-t}\,dt
       \ll \frac1p
\]
to the sum of these integrals. The measure of the interval
is \((\log U)/2\), so the mean tends to zero. Both
nonnegative quantities tend to zero together at suitable
choices of \(t\), giving~\eqref{eq:windows129}.
\end{proof}

\begin{example}
For \(X_j=2^{2^{j!}}\), let \(\mathcal J\) be the union
of the intervals \([X_{2j},X_{2j+1}]\), \(j\ge1\).
The recursive set
\[
             S_-\cup((S_+\setminus T')\cap\mathcal J)
\]
has upper logarithmic prime density \(1/2\) and lower
logarithmic prime density zero. Indeed
\(\log\log X_j=o(\log\log X_{j+1})\).
At the right endpoints the last interval alone gives
the required upper density by partial summation, and at
the next left endpoints all earlier intervals together
are negligible. The set \(S_-\) has logarithmic prime
density zero, and \(\sum_{p\in T'}1/p\) converges.
\end{example}

\begin{example}
Take \(Y_j=2^{24\cdot 2^{j^2}}\), \(j\ge1\), and let
\(\mathcal I\) be the union of the two intervals in
\eqref{eq:windows129} at these scales with \(\eta=1/24\).
Then
\[
         S=S_-\cup\big((S_+\setminus T')\cap\mathcal I\big)
\]
is recursive, avoids the entire designated set \(T'\),
and satisfies~\eqref{eq:windows129}. Indeed the primes one
modulo four missing from \(S_+\) have relative density zero,
as does \(T'\). Moreover
\(\sum_{p\in S,\ p\le X}1/p=o(\log\log X)\). The contribution
of \(S_-\) has this bound by partial summation, and each pair
of intervals contributes \(O(1)\) while only
\(O(1+\sqrt{\log\log X})\) pairs meet \([2,X]\).
\end{example}

\subsection{A density obstruction to two primes near the square root}
\label{sec:twoblock129}

Suppose we ask for both \(b\) and \(Q(b,n)\) to be new
primes. For \(q=Q(b,n)\), keeping \(b\) within a fixed
multiple of \(\sqrt q\) can fail for every fixed choice of
the coefficients on the same ring. Even a prescribed
subpower enlargement of this range can fail.

\begin{proposition}\label{prop:twoblock129}
Let \(H_m\) be a computable sequence of nonnegative integers
with \(H_m=o(m)\). There exists a recursive set of primes
\(S_-\subseteq S\subseteq S_+\) of relative prime density
\(1/2\) with the following property. For every fixed positive
integer \(D\equiv2\bmod4\), there are only finitely many
triples \(a,b,q\) satisfying
\[
 \begin{gathered}
 a\in\Z,\qquad b\ \text{prime},\qquad q\in S\setminus S_-,
 \qquad D b^2-a^2=q,\\
 b\le 2^{H_m}\sqrt q,\qquad m=\lfloor\log_2 q\rfloor .
 \end{gathered}
\]
In particular this holds simultaneously for all fixed
\(A,c,L,r\) in Lemma~\ref{lem:fast129} on putting \(D=Ac\)
and \(a=rb+Ln\), even without imposing \(b\in S\).
\end{proposition}

\begin{proof}
For \(Y=2^m\) let \(E_{D,m}\) consist of all primes
\(q\in[Y,2Y)\) admitting such a representation before any
restriction on membership in \(S\setminus S_-\).
We first show that, for each fixed \(D\),
\begin{equation}\label{eq:twoblock129}
          |E_{D,m}|\ll_D (1+H_m)Y/m^2.
\end{equation}
Use the fundamental interval from the proof of
\eqref{eq:moment129p}. With \(\varepsilon_D>1\) the positive
norm-one generator of \(\Z[\sqrt D]\), write
\[
      |a|+b\sqrt D=\varepsilon_D^j(x+y\sqrt D),\qquad
      \sqrt q\le x+y\sqrt D<\varepsilon_D\sqrt q .
\]
Here \(x,y\) are integers and \(Dy^2-x^2=q\). Since the
left side lies between \(\sqrt q\) and
\(2^{H_m+1}\sqrt{Dq}\), we have \(0\le j\ll_D 1+H_m\).
By conjugation \(|x|,|y|\ll_D\sqrt{Y}\). In the notation
of \eqref{eq:pair129p}, \(b=\ell_j(x,y)\). Both \(q\)
and \(b\ge\sqrt{Y/D}\) exceed \((2Y)^{1/3}\) for large
\(m\). The diagonal estimate in \eqref{eq:pair129p} at
scale \(2Y\) therefore gives \(O_D(Y/m^2)\) pairs for
each \(j\), uniformly over these \(o(m)\) indices. Summing
over \(j\) proves \eqref{eq:twoblock129}.

Enumerate \(D_i=4i-2\) for \(i\ge1\). In block \(m\ge1\)
compute \(E_{D_i,m}\) for each \(1\le i\le m\) by finite
search. Retain this set for deletion if
\[
          |E_{D_i,m}|\le
          2^{-i}\frac{Y}{m}\sqrt{\frac{1+H_m}{m}},
\]
and otherwise skip it in this block. The comparison is
exact after squaring. Let \(E\) be the union of the
retained sets over all blocks. For each fixed \(i\),
\eqref{eq:twoblock129} bounds the ratio of the count to
its threshold by \(O_{D_i}(2^i\sqrt{(1+H_m)/m})=o(1)\).
Thus every sufficiently late block retains \(E_{D_i,m}\).
No bound on the implied constant enters the algorithm.

Since \(\sum_{i\ge1}2^{-i}=1\), we delete at most
\(o(2^m/m)\) primes in block \(m\). Summing the dyadic
bounds gives \(|E\cap[1,X]|=o(X/\log X)\). Set
\[
              S=S_-\cup(S_+\setminus E).
\]
The set \(E\) is recursive since testing any given prime
requires only its own block. The assertions about \(S\)
now follow from Theorem~\ref{th:lit128} and eventual
retention for each fixed \(i\).
\end{proof}

For example, \(H_m=\lfloor\sqrt m\rfloor\) gives a single
ring on which every range \(b\le\sqrt q\,(\log q)^C\)
with fixed \(C>0\) has only finitely many such triples
for each fixed \(D\). The ring in the proposition may depend
on the chosen sequence \(H_m\). The argument leaves open
larger \(b\), primes \(q\in S_-\), and other ways of
obtaining denominators with at most two additional primes.

\section[Disjoint sets of denominator primes]{Disjoint sets of denominator primes for the same equations}
\label{sec:block129}

The preceding constructions make \(S_-\) available in every
ring. A single elliptic point uses only finitely many of its
primes. By choosing the point before choosing the remaining
denominators we can remove the common lower set altogether.

Write \(\operatorname{supp}(P')\) for the primes of the common
denominator of a rational tuple and put
\[
       \mathfrak w(U):=\sum_{q\in U}
                        \frac{(\log q)^{1/3}}{q^{2/3}} .
\]
Call a sequence of nonempty finite sets of primes \(B_s\),
\(s\ge1\), separated if \(\max B_s<\min B_{s+1}\).
We retain the upper set \(S_+\) of Theorem~\ref{th:lit128}.
In this section \(M_0\) is any odd degree number field with
\(E_5(M_0)=E_5(\Q)\), or a union of a nested sequence of
such fields. This includes \(\Q\).

\begin{theorem}\label{th:block129}
For any positive rational \(\epsilon\) and total computable
function \(f_0:\mathbb N\to\mathbb N\), there is a computable
separated sequence \(B_s\subseteq S_+\) with
\[
     \min B_s>f_0(s),\qquad
     \mathfrak w(B_s)<\epsilon\,2^{-s}.
\]
Suppose \(S\subseteq S_+\) contains \(B_s\) for infinitely
many \(s\). Over every ring
\[
       \Z[S^{-1}]\subseteq R\subseteq\mathcal O_{M_0}[S_+^{-1}]
\]
the sextic \(A_6\) with both input maps of
Theorem~\ref{th:six128} gives the same representations, and
the polynomial time reduction to two variables of
Theorem~\ref{th:bin128} still holds.
For every affirmative input, every sufficiently late block
by itself supplies a rational solution of the corresponding
equation. For the sextic it supplies points with squarefree
denominator outside \(S_-\) supported on two or three primes.
The points from the available blocks form a Zariski dense
set. For a finite list of affirmative sextic inputs the
density holds in the product. For lists of length at least two
the only shared prime
outside \(S_-\) is the common prime of Corollary~\ref{cor:threesync129}.
\end{theorem}

A point supported on a block uses some or all of its primes.
The stage at which all blocks start to work may depend
on the affirmative input. No decision procedure for that
stage is used.

\begin{lemma}\label{lem:cheap129}
For a fixed affirmative input of either construction and
a fixed completion and nonempty open arc used in its proof,
write \(U_p\) for the good primes where \(P\) has order
\(p\), for each admissible prime index \(p\).
These are nonempty finite pairwise disjoint subsets of
\(S_-\). For every \(\delta>0\) and every finite set
of primes \(F_0\), infinitely many admissible \(p\) satisfy
\[
       U_p\cap F_0=\varnothing,\qquad
                  \mathfrak w(U_p)<\delta .
\]
The conclusion applies to the primes of the denominators
of \(X,j,Z\) before the sextic lift, and to the two
coordinates of the cubic.
\end{lemma}

\begin{proof}
By the progression and arc argument of
Section~\ref{sec:lit128}, there are \(\gg N/\log N\)
admissible primes in \([N,2N]\), with a constant depending
on the fixed data. For the binary construction take the
arc with corner \(50\) in Theorem~\ref{th:bin128}.
In both cases the arc and the progression make the
matrix test hold. For a good prime \(q\), the multiple
\([p]P\) reduces to the origin precisely when the reduction
order divides \(p\). The point \(P\) is integral, so the
order is then \(p\). Such a prime exists by
Lemma~\ref{lem:orders70}. The denominator calculation in
Section~\ref{sec:lit128} removes the primes at two, three
and five for the indicated indices. The imposed congruences
cancel the moduli in the affine coordinate changes, to full
precision also in the binary construction. Thus no other
primes occur. Conversely each \(q\in U_p\) is outside the
moduli and occurs in the denominator of the first coordinate.
The distinct orders give disjointness.

Write \(h\) for the logarithmic height of the \(x\)-coordinate.
By the canonical height estimate in
Lemma~\ref{lem:orders70},
\[
       \sum_{q\in U_p}\log q\le h([p]P)\ll p^2.
\]
The zero relative density of \(S_-\) in
Theorem~\ref{th:lit128} and partial summation give
\[
 \mathfrak w(S_-\cap[2,Y])=
              o\big(Y^{1/3}(\log Y)^{-2/3}\big).
\]
Indeed the counting function is \(o(t/\log t)\), and the
absolute derivative of the weight is
\(O(t^{-5/3}(\log t)^{1/3})\).

Fix \(C>1\), set \(Y=CN^3/\log N\), and sum over the
admissible primes of this dyadic interval. Disjointness
bounds the contribution up to \(Y\) by \(o_C(N/\log N)\).
For \(q>Y\), divide the weight by \(\log q\) before
using the height bound. The total is at most
\[
      (Y\log Y)^{-2/3}
                  \sum_{N\le p\le 2N,\ p\ {\rm prime}} O(p^2)
             \ll C^{-2/3}N/\log N .
\]
First let \(N\) tend to infinity and then let \(C\) tend to
infinity. The mean cost per admissible index tends to zero.
Only finitely many indices can meet \(F_0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:block129}]
Enumerate the affirmative instances in parallel, using the
computably enumerable sets \(W_i\) for both sextic input
maps and ordinary integral tuples for the circuit systems.
At stage \(s\) take the finite list reported in the first
\(s\) steps, retaining each previous instance. Include one
fixed soluble circuit at every stage. For the sextic give
each reported instance \(s\) separate copies, so that a
finite list with repetitions can be used later.

Seek the following finite configuration over the rationals.
For each binary instance take one solution. For each copy
of a sextic instance take \(s\) distinct base points \((j,Z)\)
and over each of them \(s\) solutions with distinct \(w\).
Use the coordinates of~\eqref{eq:six128}.
Require all these base points to have distinct prime indices
and all the sextic denominators outside \(S_-\) to have
the common prime and the mutually coprime remaining factors
of Corollary~\ref{cor:threesync129}, across all chosen lifts.
The common prime requirement is empty in the absence of
sextic instances. Let \(B_s\) be the union of the actual
denominator supports. Require it to be nonempty, contained
in \(S_+\), above all previous blocks, above \(s,f_0(s)\)
and of cost less than \(\epsilon 2^{-s}\).

To see existence, choose the finitely many base points
and binary solutions successively by Lemma~\ref{lem:cheap129},
avoiding previously chosen primes. Their total cost can be
made arbitrarily small. For each base point the rational
difference \(A/c\) has denominator supported on its own
\(U_p\). Use the simultaneous sieve in the proof of
Corollary~\ref{cor:threesync129} on the full list of these
differences, with \(\mathcal S=S_+\setminus S_-\).
The proof supplies arbitrarily large grids above the
\emph{chosen} base points. The denominators of the two
new coordinates divide \(cb\) and \(Q\), respectively,
after cancellation at the modulus. Hence no further primes
of \(S_-\) enter. Only a bounded number of additional
primes is needed for this stage, all arbitrarily large.
Their total cost can therefore be made arbitrarily small
as well.

All searches are effective. Enumerate the finite rational
configurations and their positive index certificates by
increasing size, testing the equations, the multiples of
\(P\), the denominators and all finite restrictions.
For a strictly rational cost test, use for each prime \(q\)
the least integral power of two at least
\[
        \big((1+\lfloor\log_2 q\rfloor)/q^2\big)^{1/3}.
\]
Comparison after cubing is exact. This majorant is within
a fixed factor of the desired weight, so the preceding
existence proof still gives termination. This construction
does not require an effective rate of convergence in the
prime estimates.

A negative input has no point in the upper ring by the
original theorems with \(S=S_+\). All affirmative instances
eventually appear and then occur on every subsequent block.
The reduction producing the equations is unchanged. In
particular its time bound for circuits does not include
the separate construction of the blocks.
For the cubic the denominators are nontrivial and coprime
between different blocks, so the infinitely many distinct
points are dense in the curve.

For the sextic, work on the open product of the affine
elliptic curve and the \(w\)-line from Theorem~\ref{th:six128}.
Clear the nonzero denominators of a polynomial in the original
coordinates there. On a sufficiently late available block,
vanishing at \(s\) distinct values of \(w\) forces each
coefficient to vanish at that base point. A coefficient
which is nonzero on the curve can have only finitely many
zeros. Since there are \(s\) distinct base points for each
copy, this forces the polynomial to vanish identically.
For the product, take distinct copies of the requested
instances. The argument is uniform in the other coordinates
after they have been fixed. Indeed the degrees in \(w\)
are bounded by those of the cleared polynomial, and the
coefficients on the projective elliptic curve have poles
bounded by a fixed divisor, obtained from the pole divisors
of the finitely many monomials. The degree of this divisor
bounds the number of distinct zeros of any nonzero
specialisation. Applying the argument one coordinate at a
time on the Cartesian grid gives density in the product.
\end{proof}

\begin{corollary}\label{cor:disjoint129}
There are uniformly recursive, pairwise disjoint infinite
prime sets \(S_j\) for \(j\ge0\), with
\(\mathfrak w(\bigcup_j S_j)<\epsilon\), on each of which
both reductions hold. They continue to hold after deleting
any finite set of primes from any \(S_j\). The same holds
for their full union and for every intermediate support
inside \(S_+\) containing infinitely many full blocks.
\end{corollary}
\begin{proof}
Give block \(B_s\) to \(S_{v_2(s)}\). Membership of \(q\)
is decided by computing blocks until their minimum exceeds
\(q\). Each set receives infinitely many nonempty blocks,
and finite deletion spoils only finitely many. The bound
follows by summing the costs.
\end{proof}

For \(i\ne j\) one has
\(\Z[S_i^{-1}]\cap\Z[S_j^{-1}]=\Z\) by reduced
denominators. The sextic at an affirmative input has dense
sets of points on both sides and no integral point by
Theorem~\ref{th:six128}. In particular, solvability on
every tail of the block sequence cannot by itself give
solvability over their intersection.

\begin{lemma}\label{lem:cmcost129}
For a prime \(p\equiv1\bmod4\), let
\[
       U_p=\{q\text{ of good reduction for }E_5:t_q=p\}.
\]
These nonempty finite sets are pairwise disjoint. Uniformly
in \(p\),
\begin{equation}\label{eq:cmcost129}
           \sum_{q\in U_p}\frac{\log q}{\sqrt q}\ll 1 .
\end{equation}
In particular, for every positive nondecreasing function
\(H\) tending to infinity,
\[
       \sum_{q\in U_p}\frac{\log q}{\sqrt q\,H(q)}
                           \ll\frac{1}{H(p)} .
\]
One may take \(H(q)=\log(2+\log q)\). Along any of the
infinite sets of prime indices given by a compatible
progression and a nonempty open arc in
Section~\ref{sec:lit128}, the last sum with this choice
can be made arbitrarily small while all of \(U_p\) exceeds
any given bound. The same holds when finitely many further
compatible congruences are imposed on the indices.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:orders70} gives nonemptiness and identifies
\(U_p\) with the good prime divisors of the denominator
of \(x([p]P)\), since \(P\) is integral. Distinct orders
give disjoint sets. Each \(q\in U_p\) is one modulo four
by Section~\ref{sec:lit128}. The group \(E_5(\F_q)\)
contains its full two-torsion and a point of order \(p\).
Hence \(4p\le(\sqrt q+1)^2\), so \(q>p\).

Write \(p=u^2+v^2\) with \(u,v>0\) and put
\(\pi=u+iv\). Fix a square root of \(-1\) modulo \(q\)
and write \(\bar P\) for the reduction of \(P\). As in
Section~\ref{sec:lit128}, Frobenius acts on \(E_5[p]\)
as \(a+b[i]\) with \(a,b\in\Z\) and \(a^2+b^2=q\).
Put \(\varphi=a+bi\in\Z[i]\) and denote Gaussian norm
by \(\mathrm N\). Separate two cases.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that \(\bar P,[i]\bar P\) are dependent over
\(\F_p\). Then \([i]\bar P=[s]\bar P\) with
\(s^2\equiv-1\bmod p\), so \(u\equiv\pm sv\bmod p\).
Since \([i]\) negates the abscissa,
\[
                  x([u]P)+x([v]P)\equiv0\bmod q.
\]
Both terms are integral at \(q\), since \(0<u,v<p\).
Their sum is nonzero over \(\Q\). Opposite rational
abscissas would make the two squared ordinates negatives
of one another, forcing both multiples to be torsion.
By the height estimate in the proof of
Lemma~\ref{lem:orders70}, the logarithm of the absolute
numerator of this fixed sum is \(O(u^2+v^2)=O(p)\).
Thus the sum of \(\log q\) in this case is \(O(p)\).
Since Frobenius fixes \(\bar P\), we have
\(a+bs\equiv1\bmod p\). Hence \(\varphi-1\) is divisible
by \(\pi\) or \(\bar\pi\).

\item If the points are independent, they give an
\(\F_p\)-basis of \(E_5[p]\) consisting of
\(\F_q\)-rational points. Thus Frobenius acts
as the identity. Applying \(a+b[i]\) to \(\bar P\)
gives \(a\equiv1,\ b\equiv0\bmod p\). Hence \(p\)
divides \(\varphi-1\) in \(\Z[i]\). The denominator
of \(x([p]P)\) gives \(\sum\log q\ll p^2\) in this
case by Lemma~\ref{lem:orders70}.
\end{enumerate}

Accordingly it suffices to treat at most three sets of
primes, each with a fixed \(\gamma\in\{\pi,\bar\pi,p\}\)
and \(d=\mathrm N\gamma\in\{p,p^2\}\), satisfying
\[
   q=\mathrm N(1+\gamma z),\qquad
   z\in\Z[i]\setminus\{0\},\qquad \sum_q\log q\ll d.
\]
In each set \(q\gg d\) and the number up to \(X\) is
\(O(X/d)\) by counting \(z\) in a disc of radius
\(2\sqrt{X/d}\). For \(d^{3/2}\le X\le d^2\) we claim the
uniform improvement
\begin{equation}\label{eq:cmcount129}
                    \#\{q\le X\}\ll\frac{X}{d\log d}.
\end{equation}

Indeed put \(T=X/d\) and enclose the disc in a square
of side \(4\sqrt T\). For each prime \(\ell\ge7\)
other than \(p\), the map \(z\mapsto1+\gamma z\)
permutes the residue pairs modulo \(\ell\). The proportion
where the norm vanishes is therefore
\[
 g(\ell)=
 \begin{cases}
       2/\ell-1/\ell^2 & \ell\equiv1\bmod4,\\
       1/\ell^2 & \ell\equiv3\bmod4 .
 \end{cases}
\]
Use only the first progression in the Selberg upper bound
of the proof of \eqref{eq:pair129p}, with \(Y\) there
replaced by \(T\) and cutoff \(R=T^{1/100}\). Every
prime value in our set exceeds \(R\) since \(q>p\)
and \(T\le p^2\). The residue count for a squarefree
modulus \(l\) has error \(O(\sqrt T\,l+l^2)\) independent
of \(\gamma\). As \(1/\ell\le g(\ell)\le2/\ell\) on
the chosen progression, the same weights give total error
\(O(\sqrt T R^6+R^8)\). The bound for the main term is
\[
 T\prod_{\substack{7\le\ell<R^\eta,\ \ell\ {\rm prime}\\
       \ell\equiv1\bmod4,\ \ell\ne p}}
            (1-1/\ell)^2\ll T/\log T
\]
up to a constant, for a sufficiently small fixed
\(\eta>0\), by Mertens' theorem in progressions.
Since \(\log T\ge(\log d)/2\), this proves
\eqref{eq:cmcount129}.

For \(q\le d^{3/2}\) dyadic summation of the elementary
count gives a contribution \(O(d^{-1/4}\log d)\) to
\eqref{eq:cmcost129}. From \(d^{3/2}\) to \(d^2\) use
\eqref{eq:cmcount129}. Each dyadic block ending at \(X\)
contributes \(O(\sqrt X/d)\), whose sum is \(O(1)\).
For \(q>d^2\) the bound \(d^{-1}\sum_q\log q\ll1\)
suffices. This proves \eqref{eq:cmcost129}.
The remaining assertions follow from \(q>p\) and the
order-eight row \(p\equiv5\bmod8\) of the unchanged
congruence table. For the indicated computable \(H\)
one can find suitable indices by enumeration, factoring
the coordinate denominators and testing strict bounds
by successively refined rational enclosures in parallel.
\end{proof}

\subsection{A choice of weights approaching the exponent one half}
\label{sec:weight129c}
Let \(h_j:\mathbb N\to\mathbb N_{\ge1}\), \(j\ge1\), be a
uniformly computable sequence of functions, each tending to
infinity. We impose no monotonicity or computable rate of growth.

\begin{corollary}\label{cor:cost129}
In Theorem~\ref{th:block129} one can also arrange that
\(U=\bigcup_s B_s\) satisfies
\[
          \sum_{q\in U}\frac{\log q}{\sqrt q\,h_j(q)}
                                <\infty\qquad(j\ge1).
\]
In particular one can obtain, for any fixed \(\epsilon>0\),
a union satisfying
\[
       \sum_{q\in U}
          \frac{\log q}{\sqrt q\,\log(2+\log q)}<\epsilon .
\]
For this same union \(\sum_{q\in U}(\log q)^{1-\nu}/\sqrt q\)
converges for every \(\nu>0\).
\end{corollary}

\begin{proof}
For a fixed \(j\) and an admissible index \(p\), use
Lemma~\ref{lem:cmcost129} and the fact that
\(\min U_p\to\infty\). They give
\[
 \sum_{q\in U_p}\frac{\log q}{\sqrt q\,h_j(q)}
 \ll\frac1{\min_{q\in U_p}h_j(q)}=o(1).
\]
The indices of both constructions satisfy \(p\equiv5\bmod8\),
as required in the lemma. At stage \(s\) impose the first
\(s\) additional cost tests with budget \(\epsilon 2^{-s}\)
each. The finite number of indices and extra primes needed
at that stage can be chosen successively with all these
costs arbitrarily small. The earlier weight
\((\log q)^{1/3}q^{-2/3}\) divided by
\((\log q)q^{-1/2}\) also tends to zero. Thus all the tests
can be met simultaneously, without needing a common rate.
For a rational majorant use
\((1+\lfloor\log_2 q\rfloor)/(\lfloor\sqrt q\rfloor h_j(q))\).
Only finitely many stages precede each particular test.

For the displayed example include as \(h_1\) the bit length
of the bit length of \(q\), which is comparable to
\(\log(2+\log q)\). In fact it is at most
\(4\log(2+\log q)\) for \(q\ge2\), by
\(1+\log_2(1+\log_2 q)\le4\log(2+\log q)\).
Choose a positive rational budget less than \(\epsilon/4\).
The last conclusion follows from
\(\log(2+\log q)=o((\log q)^\nu)\).
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}